\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Riemannian three-manifolds as hypersurfaces of Euclidean four-space: the realizability operator, its symbol, and its linearisation at the round sphere},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Riemannian three-manifolds as hypersurfaces of Euclidean
four-space: the realizability operator, its symbol, and its
linearisation at the round sphere}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{October 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
For a Riemannian three-manifold \((\Sigma, g)\) with negative Einstein
endomorphism \(\mathbb M = -G\), the Gauss equation of a hypersurface of
\(E^4\) reads \(\mathbb M = \mathrm{adj}\,K\). On
\(\{\det\mathbb M > 0\}\) it is solved identically by
\(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\). Realizability with
nondegenerate second fundamental form is therefore one equation,
\(F(g) = \mathrm{Cod}(\tilde K(g)) = 0\). This reduction is classical
(Beez, Killing, Thomas), and the zero set of \(F\) has been
characterized intrinsically (Rivertz; Agaoka and Hashinaga). We study
\(F\) as a nonlinear operator on metrics.

\begin{itemize}
\tightlist
\item
  \textbf{The symbol.} At every nondegenerate point the principal symbol
  of \(F\) has rank two. Its kernel is the diffeomorphism directions
  plus the normal direction \(K\): exactly the symbol of the linearised
  immersions, at every covector and on both branches. So \(F\) is
  injective modulo the linearised immersions everywhere, and is nowhere
  elliptic modulo diffeomorphisms alone.
\item
  \textbf{Transverse-traceless tensors.} The symbol is injective on
  transverse-traceless tensors at \(\xi\) iff
  \(\xi^{\mathsf T}(\sigma_1g - K)\xi \neq 0\). So the
  transverse-traceless slice serves exactly where the first Newton
  tensor is definite, and a slice adapted to \(K\) serves everywhere.
\item
  \textbf{The count.} The nine Codazzi components satisfy four
  identities, which leaves five conditions per point, at every
  nondegenerate shape operator. Cartan's test holds there with equality
  at order three, and the formal solutions of the symbol are exactly the
  linearised immersions.
\item
  \textbf{Meagreness.} On a closed three-manifold the zero set of \(F\),
  which contains the realizable metrics, is nowhere dense in the
  nondegenerate domain.
\item
  \textbf{The round sphere.} On transverse-traceless tensors the
  linearisation is \(\mathrm{Cod}\circ\tfrac12(-\Delta + 2)\), with
  singular values \(n(n^2-1)/\sqrt2\) at level \(n\), and the bound
  \(\lVert DF\,h\rVert^2 \geq 288\lVert h\rVert^2\). At the round sphere
  \(DF\) is the linearised Cotton operator, and its dual on TT, with
  eigenvalues \(\pm n(n^2 - 1)\), is Branson's third-order conformal
  intertwiner. The regularised count of transverse-traceless modes is
  \(10 = \dim SO(4,1)\). The straight path along a kernel direction
  leaves the realizable set at second order, while the radial lift stays
  in it.
\item
  \textbf{Shells.} For metrics foliated by round 2-spheres we solve in
  closed form the first-order problem for deformations of the radial
  coefficient by a shell harmonic. We write down the metrics of all
  hypersurfaces swept by round 2-spheres: the radial coefficient is
  \(H^2 + (\alpha + \Phi\,b\cdot\hat n)^2\), with \(b\) a free tilt of
  the spheres' 3-planes. So the \(\ell = 1\) first-order direction is
  realized exactly by a tilt, with no in-plane drift of the centres. An
  in-plane drift realizes it together with a shear of the shell labels.
  An intrinsically round shell need not be extrinsically round: an
  explicit rigid hypersurface on the convex branch has intrinsically
  round shells that lie in no 3-plane. Written with the drifting Möbius
  chart, the shells are umbilic exactly for the swept spheres.
\item
  \textbf{The rest.} We treat the degenerate locus through two
  polynomial forms of the equation. One of them is Rivertz's six
  equalities in tensor form: its six components span the same space of
  polynomials. We give Gauss--Codazzi as the flatness of two real
  \(\mathfrak{su}(2)\) connections, the connection form of Lawn and
  Roth's two-spinor characterization; on the nondegenerate domain,
  realizability is equivalent to a single parallel spinor.
\end{itemize}

Every displayed result is reproduced by a script; Appendix V indexes
them.
\end{abstract}

\emph{This paper supersedes, for local questions, the author's earlier
mathematics papers 1, 2 and 4 (Thrussell 2026a, b, d). Appendix C lists
every statement that changes. A companion paper treats the global
questions.}

\emph{The verification scripts for this paper (tests 325--327, 329--344,
354, 625--627, 629, 640, 666, 3001, 3012 and 3013, their library and
their run log) are deposited with it at Zenodo, DOI
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}.
The author's earlier work is archived under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{The question.} Which Riemannian three-manifolds are
hypersurfaces of Euclidean four-space? Isometric embedding has two
classical regimes. In the \(C^1\) category, codimension one already
suffices locally for every metric, and globally whenever there is a
short immersion (Nash 1954; Kuiper 1955). In the \(C^2\) category the
second fundamental form exists and is constrained by the intrinsic
curvature through the Gauss and Codazzi equations. This paper is about
the rigid regime, in the one dimension where the constraint takes a
special form.

\textbf{Why dimension three.} For a hypersurface
\(\Sigma^n \subset E^{n+1}\) the Gauss equation
\(R_{abcd} = K_{ac}K_{bd} - K_{ad}K_{bc}\) has \(n^2(n^2-1)/12\)
components and the second fundamental form has \(n(n+1)/2\). At
\(n = 2\) there is one equation, \(\det K = \kappa\), for three
unknowns. The problem is then a single Monge--Ampère equation for a
height function, determined rather than overdetermined:

\begin{itemize}
\tightlist
\item
  analytic metrics always realize locally (Janet 1926; Cartan 1927);
\item
  smooth metrics realize locally under sign conditions on the curvature
  (Lin 1985, 1986);
\item
  local realization can fail, but only by delicate constructions
  (Pogorelov 1971 at finite regularity; Nadirashvili--Yuan 2002, smooth
  metrics with no \(C^3\) realization).
\end{itemize}

At \(n = 3\) the counts agree, six and six. The Gauss equation is then
an algebraic system for \(K\) that can be solved in closed form, and the
Codazzi equation becomes a condition on the metric alone. For
\(n \geq 4\) the Gauss equation overdetermines \(K\). Codazzi then
follows from Gauss when the second fundamental form has rank at least
four (Thomas 1936), so the criterion carries no separate content (§10).

\textbf{The reduction.} In dimension three the Gauss equation contracts,
with no loss, to a statement about the Einstein tensor. Writing
\(\mathbb M = -G\) as an endomorphism,
\[\mathbb M = \mathrm{adj}\,K, \tag{1.1}\] the adjugate of the shape
operator (§2). Where \(\det\mathbb M > 0\) the tensor
\[\tilde K = \sqrt{\det\mathbb M}\;\mathbb M^{-1} \tag{1.2}\] satisfies
\(\mathrm{adj}\,\tilde K = \mathbb M\) for every metric, realizable or
not. When \(\det K \neq 0\), the second fundamental form of any
realization is \(\pm\tilde K\). Realizability with nondegenerate second
fundamental form is therefore the vanishing of the \textbf{realizability
operator}
\[F(g) = \mathrm{Cod}\big(\tilde K(g)\big), \qquad \mathrm{Cod}(K)_{abc} = \nabla_aK_{bc} - \nabla_bK_{ac}. \tag{1.3}\]
\(F\) is a third-order nonlinear operator on metrics. Its values lie in
the nine-dimensional bundle of tensors antisymmetric in their first two
indices.

\textbf{What is classical.} The determination of \(K\) by the metric is
the rigidity theorem of Beez (1876) and Killing (1885): a hypersurface
of \(E^{n+1}\) whose second fundamental form has rank at least three is
locally rigid. Thomas (1936) characterised Riemannian spaces of class
one algebraically. His paper already contains, in other notation:

\begin{itemize}
\tightlist
\item
  the double-adjugate identity
  \(\mathrm{adj}\,\mathrm{adj}\,K = (\det K)K\) (his (9.3));
\item
  the clearing of the square root by a factor \((\det\mathbb M)^{3/2}\)
  (his §10);
\item
  the continuity of the sign field on simply connected domains (§9);
\item
  the sufficiency of his conditions over simply connected spaces of type
  at least three (§11).
\end{itemize}

Further work:

\begin{itemize}
\tightlist
\item
  Allendoerfer (1939) extended rigidity to higher codimension, and
  Berger, Bryant and Griffiths (1983) sharpened the generic picture.
\item
  Vilms (1977) identified the curvature operator on \(\Lambda^2\) and
  its determinant condition.
\item
  Fodor (2019) reached the same sign structure through the logarithm of
  the curvature operator.
\item
  In the literature on metrics of embedding class one, the reduction to
  Gauss-then-Codazzi goes back to Eiesland (1925). Karmarkar (1948) gave
  the eliminant for spherically symmetric metrics, and Pandey and Sharma

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1981}
  \tightlist
  \item
    showed that it needs a nondegeneracy hypothesis, the analogue of
    \(\det\mathbb M > 0\).
  \end{enumerate}
\item
  Rivertz (1999) found, beyond the sign condition, six polynomial
  equalities in the curvature and its first derivative that a
  hypersurface metric must satisfy. Agaoka and Hashinaga (2022) proved
  that they suffice. A simply connected three-manifold whose curvature
  determinant \(\lvert\tilde R\rvert\), which is \(\det\mathbb M\) up to
  a positive factor, vanishes nowhere is locally a hypersurface of
  \(\mathbb R^4\) iff \(\lvert\tilde R\rvert > 0\) and the six
  equalities hold. They solve Gauss by \(2\times2\) minors divided by
  \(\sqrt{\lvert\tilde R\rvert}\), which is (1.2) in components. That is
  an intrinsic characterization of the zero set of \(F\) on
  \(\mathcal U\). They do not study the operator: its symbol,
  involutivity, linearisation or degenerate locus. Proposition 8.1 gives
  a polynomial form of \(F\) with the bidegree of Rivertz's equalities,
  and Theorem 8.6 shows that its six components and Rivertz's six
  equalities span the same space.
\end{itemize}

In Lorentzian signature the tensor (1.2) appears in Bryan, Ivaki and
Scheuer (2019), with a Minkowski ambient and negative curvature. Their
result: \(\sqrt{\det\mathcal E}\,\mathcal E^{-1}\) is Codazzi iff the
universal cover embeds in \(\mathbb R^{3,1}\) as a locally convex
spacelike hypersurface. They also show that the Einstein volume is
monotone along the cross curvature flow of Chow and Hamilton (2004).

The identity (1.1) is the case \(k = 2\) of the classical fact that the
Einstein tensor of a hypersurface of flat space is minus its second
Newton transformation (Reilly 1973). Equivalently, it is the intrinsic
character of the even-order elementary symmetric functions (Labbi 2007).
Codazzi tensors on space forms are classified locally by Ferus (1981);
see also Derdziński and Shen (1983), Derdziński's appendix in Besse
(1987), and Merton (2013).

\textbf{What this paper does.} We take the reduction as given and study
the operator \(F\) on the space of metrics: its symbol and the slices on
which it is injective, how overdetermined it is, the size of its zero
set, its linearisation at the round sphere, its behaviour on a non-round
family where it can be solved completely, its degenerate locus, and a
chiral form. Along the way we write down the metrics of all
hypersurfaces swept by round 2-spheres. This shows that a sphere in
\(E^4\) can realize an \(\ell = 1\) change of its radial coefficient by
tilting as well as by translating. Results credited in the text to
\emph{an independent machine-assisted audit (October 2026)} are that
audit's own; Appendix V describes it.

\textbf{Main results.} Throughout, \(\mathcal U\) denotes the open set
of metrics with \(\det\mathbb M > 0\).

\begin{itemize}
\tightlist
\item
  \textbf{Theorem A (§3, the reduction).}

  \begin{itemize}
  \tightlist
  \item
    The gate \(\det\mathbb M = (\det K)^2 \geq 0\).
  \item
    The Gauss equation is solved by construction, and the branch is
    \(\tilde K = \mathrm{sign}(\det K)\,K\).
  \item
    \(\mathbb M > 0\) exactly on the locally convex branch.
  \item
    Global sufficiency on simply connected \(\Sigma\). The round
    \(\mathbb{RP}^3\) shows that the hypothesis is needed.
  \item
    A complete, two-ended, non-convex example on the indefinite branch.
  \end{itemize}
\item
  \textbf{Theorem B and Corollary 4.2 (§4, the symbol).}

  \begin{itemize}
  \tightlist
  \item
    At every nondegenerate point and every covector \(\xi \neq 0\),
    \(\sigma(\xi)\) has rank exactly two, with kernel the gauge
    directions plus \(\mathrm{span}\{PKP\}\), \(P\) the projection off
    \(\xi\).
  \item
    That kernel is exactly the symbol of the linearised immersions
    \(\mathcal L_Xg - 2\varphi K\). So \(F\) is injective modulo the
    immersions at every covector, on a slice adapted to \(K\), and is
    nowhere elliptic modulo diffeomorphisms alone.
  \item
    The symbol is injective on transverse-traceless tensors iff
    \(\xi^{\mathsf T}T_1\xi \neq 0\), where \(T_1 = \sigma_1 g - K\) is
    the first Newton tensor. So the TT slice serves where \(T_1\) is
    definite: everywhere on the convex branch, and on the indefinite
    branch iff \(k_1 + k_2\) and \(k_2 + k_3\) share a sign.
  \end{itemize}
\item
  \textbf{Theorem C (§4, involutivity).}

  \begin{itemize}
  \tightlist
  \item
    The nine components of \(F\) satisfy four identities for every
    metric. They are independent, and \(F = 0\) is exactly five
    conditions per point, at every nondegenerate shape operator.
  \item
    The symbol passes Cartan's test at order three with equality,
    \(78 = 55 + 19 + 4\), and the first prolongation adds no
    integrability condition. So \(F = 0\) is involutive, at every
    nondegenerate shape operator.
  \item
    The formal solutions of the symbol are exactly the linearised
    immersions. The general analytic solution depends on four functions
    of three variables: the immersion itself.
  \end{itemize}
\item
  \textbf{Theorem D (§5, meagreness).} On a closed three-manifold the
  zero set of \(F\), which contains the realizable metrics, is closed
  with empty interior in \(\mathcal U\), on both branches, and so
  nowhere dense.
\item
  \textbf{Theorem E (§6, the round sphere).}

  \begin{itemize}
  \tightlist
  \item
    \(\ker DF_\gamma\) is the conformal plus Lie directions, a sum that
    is not direct.
  \item
    On transverse-traceless tensors,
    \(DF_\gamma = \mathrm{Cod}\circ\tfrac12(-\Delta + 2)\), and
    \(\lVert DF_\gamma h\rVert^2 = \tfrac12\langle h, (-\Delta + 3)(-\Delta + 2)^2h\rangle \geq 288\lVert h\rVert^2\).
  \item
    At level \(n\) the singular values are \(n(n^2 - 1)/\sqrt2\). These
    are the multipliers of Branson's \(P_3\) on functions, level by
    level, because \(DF_\gamma\) is the linearised Cotton operator at
    \(\gamma\), conformally covariant.
  \end{itemize}
\item
  \textbf{Remark 6.1 and Proposition 6.3 (§6).} \(2{\star} DF_\gamma\)
  is Branson's third-order intertwiner on trace-free tensors, with
  eigenvalues \(\pm n(n^2 - 1)\) on the two chiral summands of TT, and
  closes the exact sequence
  \(0 \to \mathfrak{so}(4,1) \to \mathfrak X \to \mathrm{Sym}^2_0 \to TT \to 0\).
  The regularised count of transverse-traceless modes is
  \(\zeta(0) = 10 = \dim SO(4,1)\), a theorem: the trace-free tensors
  count zero and the conformal Killing fields are the difference. Along
  the straight conformal path, \(F\) leaves its zero set at second
  order, while the radial lift stays in it.
\item
  \textbf{Theorems F and G, Proposition 7.4, Theorems 7.8--7.9 (§7, a
  worked non-round family).}

  \begin{itemize}
  \tightlist
  \item
    On shell metrics, for deformations of the radial coefficient by a
    shell harmonic, the first-order problem is solved completely: kernel
    \(\ell \in \{0,1\}\) for that family.
  \item
    The metrics of hypersurfaces swept by round 2-spheres are written
    down exactly. Their radial coefficient is
    \(H^2 + (\alpha + \Phi b\cdot\hat n)^2\): an in-plane speed tied to
    the chart drift, plus a free tilt. The tilt realizes the
    \(\ell = 1\) kernel exactly, with no drift. The drift realizes it
    together with an \(\ell = 1\) shear of the shell labels.
  \item
    Nested shells are a future-directed timelike curve in
    \(\mathbb R^{1,3}\).
  \item
    Intrinsically round shells need not be round: an explicit
    hypersurface on the convex branch, rigid by Theorem A(3), has
    intrinsically round shells contained in no 3-plane (Theorem 7.8).
    With orthogonal \(r\)-lines and Möbius shell charts, the shells are
    umbilic iff the radial coefficient is
    \(H^2 + (\alpha + \Phi\,b\cdot\hat n)^2\), the swept spheres
    (Theorem 7.9).
  \item
    At second order on the round base, the \(\ell = 1\) obstruction is
    pure \(\ell = 2\). It is removed by the tilt or by the drift, on
    interior shells. On every base with \(\Phi' \neq 0\) the drift's
    second-order residual is a multiple of \((1 - s)^2\): a double root
    (Theorem 7.7).
  \end{itemize}
\item
  \textbf{§8, the degenerate locus:} two polynomial forms of \(F\), one
  of them Rivertz's equalities in tensor form, and what they see there.
\item
  \textbf{§9, the chiral form:} Gauss and Codazzi as the flatness of two
  \(\mathfrak{su}(2)\) connections, and realizability as a single
  parallel spinor.
\item
  \textbf{§§10--12 (not load-bearing):} why \(n = 3\), regularity, and
  higher dimensions.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{preliminaries-and-conventions}{%
\subsection{2. Preliminaries and
conventions}\label{preliminaries-and-conventions}}

\hypertarget{hypersurfaces}{%
\subsubsection{2.1 Hypersurfaces}\label{hypersurfaces}}

Let \(x : \Sigma^3 \to E^4\) be an immersion with unit normal \(N\),
induced metric \(g\) and second fundamental form
\(K_{ab} = -N\cdot\partial_a\partial_bx\), signed so that the unit
sphere with outward normal has \(K = \gamma\). The structure equations
of the flat ambient space are
\[\text{(Gauss)}\quad R_{abcd} = K_{ac}K_{bd} - K_{ad}K_{bc}, \qquad \text{(Codazzi)}\quad \mathrm{Cod}(K) = 0. \tag{2.1}\]
Conversely, on a simply connected \(\Sigma\) a pair \((g, K)\)
satisfying both is realized by an immersion, unique up to a rigid motion
(the fundamental theorem of hypersurfaces; Mardare 2003, 2005 for low
regularity).

We say that a metric \(g\) of class \(C^k\), \(k \geq 3\), is
\textbf{realizable} if it admits an isometric immersion of class \(C^3\)
into \(E^4\). Then \(K\) is \(C^1\) and both equations hold classically.
Below this regularity the questions change (§11).

\hypertarget{newton-tensors}{%
\subsubsection{2.2 Newton tensors}\label{newton-tensors}}

With \(\sigma_k\) the elementary symmetric functions of the eigenvalues
of the shape operator, the Newton transformations are
\[T_0 = g, \qquad T_1 = \sigma_1g - K, \qquad T_2 = \sigma_2g - \sigma_1K + K^2.\]
By Cayley--Hamilton, \(T_2 = \mathrm{adj}\,K\) in dimension three. In an
orthonormal eigenframe \(K = \mathrm{diag}(k_1, k_2, k_3)\) the
transformation \(T_1\) is diagonal with entries the pairwise sums
\(k_2 + k_3\), \(k_1 + k_3\), \(k_1 + k_2\). Likewise \(T_2\) has the
pairwise products.

\hypertarget{the-gauss-equation-in-dimension-three}{%
\subsubsection{2.3 The Gauss equation in dimension
three}\label{the-gauss-equation-in-dimension-three}}

Contracting (2.1) gives \(\mathrm{Ric} = \sigma_1K - K^2\) and
\(R = \sigma_1^2 - \lvert K\rvert^2 = 2\sigma_2\), so
\[G = \mathrm{Ric} - \tfrac12Rg = -(\sigma_2g - \sigma_1K + K^2) = -T_2.\]
Writing \(\mathbb M\) for the endomorphism \(-G\) (indices raised with
\(g\)), \[\mathbb M = T_2 = \mathrm{adj}\,K. \tag{2.2}\] In dimension
three the Riemann tensor is determined by the Ricci tensor, so (2.2) is
equivalent to the full Gauss equation, not merely a contraction of it.

\hypertarget{the-adjugate}{%
\subsubsection{2.4 The adjugate}\label{the-adjugate}}

For a \(3\times3\) symmetric \(K\):
\[\det\mathrm{adj}\,K = (\det K)^2, \qquad \mathrm{adj}\,\mathrm{adj}\,K = (\det K)\,K. \tag{2.3}\]
For invertible \(K\) the derivative of the adjugate is
\[D\,\mathrm{adj}_K(X) = \det K\,\big[(\mathrm{tr}\,K^{-1}X)\,K^{-1} - K^{-1}XK^{-1}\big]. \tag{2.4}\]
In an eigenframe it acts on diagonal \(X\) by the matrix
\(\partial(k_jk_l)/\partial k_i\), with determinant \(2k_1k_2k_3\), and
on the off-diagonal pair \((ij)\) by \(-k_l\), \(l \neq i, j\). Hence
\[\det D\,\mathrm{adj}_K = -2(\det K)^2,\] and \(D\,\mathrm{adj}_K\) is
invertible iff \(\det K \neq 0\), whatever the signs of the \(k_i\). In
particular \(\mathrm{adj}\) is a local diffeomorphism of symmetric
matrices near every invertible \(K\).

\hypertarget{the-operator-and-its-domain}{%
\subsubsection{2.5 The operator and its
domain}\label{the-operator-and-its-domain}}

For \(k \geq 2\) and \(\alpha \in (0,1)\) let
\[\mathcal U^{k,\alpha} = \{g \in C^{k,\alpha}\ \text{metrics on}\ \Sigma : \det\mathbb M(g) > 0\ \text{everywhere}\},\]
an open subset (on compact \(\Sigma\)). For \(k \geq 3\), (1.2) and
(1.3) define a smooth map
\[F : \mathcal U^{k,\alpha} \to C^{k-3,\alpha}(\Lambda^2T^*\Sigma\otimes T^*\Sigma).\]
It is natural: \(F(\phi^*g) = \phi^*F(g)\) for every diffeomorphism
\(\phi\). On non-compact \(\Sigma\) the same holds locally. We write
\(\mathcal U\) when the regularity is immaterial.

\hypertarget{conventions}{%
\subsubsection{2.6 Conventions}\label{conventions}}

\begin{itemize}
\tightlist
\item
  Curvature: \([\nabla_a, \nabla_b]V^c = R^c{}_{dab}V^d\) and
  \(R_{ab} = R^c{}_{acb}\). For a \((0,2)\)-tensor,
  \([\nabla_a, \nabla_b]h_{cd} = -R^e{}_{cab}h_{ed} - R^e{}_{dab}h_{ce}\).
\item
  The unit round metric \(\gamma\) on \(S^3\) has
  \(\mathrm{Ric} = 2\gamma\), \(R = 6\), \(G = -\gamma\),
  \(\mathbb M = \mathrm{Id}\) and \(\tilde K = \gamma\).
\item
  \textbf{One labelling of the \(S^3\) spectra.} Scalar harmonics at
  level \(n \geq 1\) have \(-\Delta\)-eigenvalue \(n^2 - 1\) and
  multiplicity \(n^2\). Transverse-traceless (TT) tensor harmonics exist
  for \(n \geq 3\), with rough-Laplacian eigenvalue \(\mu_n = n^2 - 3\)
  and multiplicity \(2(n^2 - 4)\), so \(\mu = 6, 13, 22, \ldots\). The
  first scalar level above the constants, \(n = 2\), is the four first
  harmonics (eigenvalue 3).
\item
  The spectrum of the unit \(S^2\), which governs the shells of §7, is
  written \(\Lambda = \ell(\ell+1)\) and never shares a glyph with the
  above.
\item
  A symmetric 2-tensor is \textbf{TT at \(\xi\)} if \(h\xi = 0\) and
  \(\mathrm{tr}\,h = 0\). This is the pointwise, symbol-level version, a
  two-dimensional space for each \(\xi \neq 0\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-algebraic-reduction}{%
\subsection{3. The algebraic reduction}\label{the-algebraic-reduction}}

\textbf{Theorem A.} \emph{Let \((\Sigma^3, g)\) be a Riemannian
three-manifold of class \(C^k\), \(k \geq 3\), and \(\mathbb M = -G\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Gate.) If \(g\) is realizable then
  \(\det\mathbb M = (\det K)^2 \geq 0\) everywhere. For constant
  curvature \(\kappa\), \(\mathbb M = \kappa\,\mathrm{Id}\) and
  \(\det\mathbb M = \kappa^3\), so a hyperbolic metric admits no
  realization on any open set.}
\item
  \emph{(Gauss by construction.) On \(\{\det\mathbb M > 0\}\) the tensor
  \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) satisfies
  \(\mathrm{adj}\,\tilde K = \mathbb M\), so \((g, \tilde K)\) satisfies
  the Gauss equation, for every metric.}
\item
  \emph{(Branch.) If \((g, K)\) satisfies the Gauss equation at a point
  with \(\det K \neq 0\), then \(K = \mathrm{sign}(\det K)\,\tilde K\)
  there. Consequently, near a point where \(\det\mathbb M > 0\), \(g\)
  is realizable with nondegenerate second fundamental form iff
  \(F(g) = 0\) there.}
\item
  \emph{(Global sufficiency.) Let \(\Sigma\) be connected and simply
  connected with \(\det\mathbb M > 0\) everywhere. Then \(g\) is
  realizable iff \(F(g) = 0\). The realization is unique up to a rigid
  motion, and for one choice of normal its second fundamental form is
  \(\tilde K\). For general connected \(\Sigma\) with
  \(\det\mathbb M > 0\) everywhere, \(F(g) = 0\) gives an immersion of
  the universal cover that is equivariant under a homomorphism
  \(\rho : \pi_1(\Sigma) \to \mathrm{Isom}(E^4)\). Then \(g\) is
  realizable iff \(\rho\) is trivial.}
\item
  \emph{(Convexity.) \(\mathbb M\) is positive definite iff \(\tilde K\)
  is definite iff a realization is locally strictly convex.
  \(\mathbb M\) is never negative definite on \(\{\det\mathbb M > 0\}\).
  If \(\det\mathbb M > 0\) and \(\mathbb M\) is indefinite, then
  \(\mathbb M\) has signature \((+,-,-)\), and \(\tilde K\) has exactly
  one principal value of sign opposite to the other two.}
\end{enumerate}

\emph{Proof.} \(\mathbb M\) is self-adjoint with respect to \(g\), so it
diagonalises in an orthonormal frame.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  This is (2.2) together with (2.3).
\item
  Let \(\mathbb M\) have eigenvalues \(m_1, m_2, m_3\), real, nonzero,
  with \(m_1m_2m_3 > 0\); no sign condition on the individual \(m_i\) is
  needed. Then \(\tilde K\) has eigenvalues
  \(\kappa_i = \sqrt{m_1m_2m_3}/m_i\), and
  \[\kappa_j\kappa_l = \frac{m_1m_2m_3}{m_jm_l} = m_i \qquad (\{i,j,l\} = \{1,2,3\}),\]
  which is \(\mathrm{adj}\,\tilde K = \mathbb M\) in the common
  eigenframe.
\item
  If \(\mathbb M = \mathrm{adj}\,K\) with \(K = \mathrm{diag}(k_i)\) and
  \(\det K \neq 0\), then \(m_i = k_jk_l\),
  \(\det\mathbb M = (\det K)^2\), and
  \(\kappa_i = \lvert\det K\rvert/k_jk_l = \lvert\det K\rvert\,k_i/\det K\).
  So \(\tilde K = \mathrm{sign}(\det K)\,K\). If \(g\) is realized near
  the point with \(\det K \neq 0\), then \(K\) is continuous with
  \(\det K \neq 0\), so the sign is locally constant and
  \(\mathrm{Cod}\,\tilde K = \pm\mathrm{Cod}\,K = 0\). Conversely,
  \(F(g) = 0\) makes \((g, \tilde K)\) a Gauss--Codazzi pair on a simply
  connected neighbourhood, which the fundamental theorem realizes.
\item
  If \(F(g) = 0\), then \((g, \tilde K)\) is a Gauss--Codazzi pair on
  \(\Sigma\), by (2). The fundamental theorem gives an immersion with
  second fundamental form \(\tilde K\), unique up to rigid motion.
  Conversely, let \(x\) realize \(g\). Then
  \((\det K)^2 = \det\mathbb M > 0\), so \(\det K\) never vanishes. By
  (3), \(K = \varepsilon\tilde K\) with
  \(\varepsilon = \mathrm{sign}\det K\) continuous, hence constant on
  connected \(\Sigma\). So \(F(g) = 0\), and reversing the normal if
  \(\varepsilon = -1\) gives second fundamental form \(\tilde K\).
\end{enumerate}

For general \(\Sigma\), apply this on the universal cover. Deck
transformations are isometries of the lifted metric, so by uniqueness
each composes the immersion with a rigid motion, and this defines
\(\rho\). An immersion of \(\Sigma\) lifts to one with trivial \(\rho\).
Conversely, trivial \(\rho\) means the immersion descends.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{4}
\tightlist
\item
  \(m_i = k_jk_l > 0\) for all \(i\) iff the \(k_i\) share a sign.
  Definiteness of the second fundamental form is local strict convexity.
  If \(\mathbb M\) were negative definite, \(\det\mathbb M < 0\). If
  exactly one eigenvalue of \(K\) has the opposite sign, say
  \(k_1 < 0 < k_2, k_3\), then \(m_1 = k_2k_3 > 0\) and
  \(m_2, m_3 < 0\). \(\square\)
\end{enumerate}

\textbf{Remark 3.1 (relation to Beez--Killing and Thomas).} Part (3) is
the Beez--Killing determination in closed form: in dimension three the
system \(k_jk_l = m_i\) has at most the two solutions \(\pm K\). Part
(2) is a different kind of statement. \(\tilde K\) is defined for every
metric in \(\mathcal U\) and satisfies Gauss whether or not the metric
is realizable. Rigidity says a solution is unique if it exists; part (2)
says a canonical candidate always exists. Part (4) is Thomas's §11 in
this notation. His continuity argument for the sign field (§9) is not
needed here, because (1.2) involves no choice of sign.

\textbf{Remark 3.2 (simple connectivity is needed).} The round metric on
\(\mathbb{RP}^3 = S^3/\{\pm1\}\) has \(\mathbb M = \mathrm{Id}\) and
\(F = 0\). The developing immersion of its universal cover is the unit
sphere, and the deck transformation acts on it by
\(\rho = -\mathrm{Id} \in O(4)\), which is not trivial. So the round
\(\mathbb{RP}^3\) is not realizable, although it satisfies \(F = 0\) and
the gate at every point.

\textbf{Example 3.3 (the indefinite branch: the Flamm hypersurface).} On
\((2m, \infty)\times S^2\) take
\[g = \Big(1 - \frac{2m}\rho\Big)^{-1}d\rho^2 + \rho^2\hat\gamma, \qquad \hat\gamma\ \text{the unit round metric on } S^2.\]
The hypersurface of revolution
\(\{(\rho\,\omega, z) : \omega \in S^2\} \subset \mathbb R^3\times\mathbb R\)
with profile \(z^2 = 8m(\rho - 2m)\) realizes it. Its principal
curvatures are
\[\kappa_{\rm mer} = -\frac{\sqrt{2m}}{2\rho^{3/2}}, \qquad \kappa_{\rm sph} = \frac{\sqrt{2m}}{\rho^{3/2}}\ \text{(twice)},\]
so \(\mathbb M = \mathrm{adj}\,K\) has eigenvalues
\((2m/\rho^3, -m/\rho^3, -m/\rho^3)\). Thus
\(\det\mathbb M = 2m^3/\rho^9 > 0\) while \(\mathbb M\) is indefinite.

\begin{itemize}
\tightlist
\item
  \textbf{Completeness.} The sheet \(\rho > 2m\) is not complete: the
  distance to \(\rho = 2m\) is finite. The complete hypersurface is the
  two-ended surface of revolution with \(\rho(z) = 2m + z^2/8m\),
  \(z \in \mathbb R\), diffeomorphic to \(\mathbb R\times S^2\). It
  carries the metric above on each sheet. On the throat \(z = 0\) it has
  \(\det\mathbb M = 1/256m^6 > 0\), so \(\det\mathbb M > 0\) everywhere.
\item
  \textbf{What it shows.} It satisfies \(F = 0\) and is not convex. So
  the convex branch is a proper part of the nondegenerate realizable
  set, and the gate (1) is necessary but not sufficient.
\item
  \textbf{The TT slice.} Its first Newton tensor is
  \(T_1 = \mathrm{diag}(2k, k/2, k/2)\) with
  \(k = \kappa_{\rm sph} > 0\), which is definite. So the TT slice
  serves along it (§4).
\end{itemize}

\textbf{Remark 3.4 (the degenerate branch).} Where \(\det\mathbb M = 0\)
the equivalence in (3) fails. The Gauss equation with \(\det K = 0\) has
large solution families, with flat metrics the extreme case (Hartman and
Nirenberg 1959). This is the regime of rank at most two, where
Beez--Killing rigidity also fails and the deformable hypersurfaces of
Sbrana (1909) and Cartan (1916) live. Section 8 treats it.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-principal-symbol}{%
\subsection{4. The principal symbol}\label{the-principal-symbol}}

Throughout this section \(g \in \mathcal U\), \(p \in \Sigma\), and we
work in a \(g\)-orthonormal frame at \(p\). We write \(K\) for
\(\tilde K(g)(p)\), which is invertible, and \(\sigma_1, \sigma_2\) for
its elementary symmetric functions. We use the \emph{formal} symbol,
which replaces each \(\partial_a\) by \(\xi_a\). It differs from the
usual symbol by a power of \(i\), which changes no rank and no kernel.

\hypertarget{the-symbol-and-its-kernel}{%
\subsubsection{4.1 The symbol and its
kernel}\label{the-symbol-and-its-kernel}}

On \(\mathcal U\) the map \(\mathbb M \mapsto \tilde K\) is a local
inverse of \(\mathrm{adj}\), so
\(D\tilde K = (D\,\mathrm{adj}_K)^{-1}\circ D\mathbb M\). \(\mathbb M\)
is of second order in \(g\) and \(\mathrm{Cod}\) adds one derivative.
Every other term of \(DF_g\), including the variation of the connection
inside \(\mathrm{Cod}\), has order at most two. Hence the third-order
symbol at \(\xi \in T^*_p\Sigma\setminus0\) is
\[\sigma(\xi) = \sigma(\mathrm{Cod})(\xi)\circ(D\,\mathrm{adj}_K)^{-1}\circ\sigma_2(D\mathbb M)(\xi),
\qquad \sigma(\mathrm{Cod})(\xi)L = \xi\wedge L,\quad (\xi\wedge L)_{abc} = \xi_aL_{bc} - \xi_bL_{ac}. \tag{4.1}\]
It maps \(\mathrm{Sym}^2T^*_p\), of dimension 6, to
\(\Lambda^2T^*_p\otimes T^*_p\), of dimension 9.

Fix \(\lvert\xi\rvert = 1\) and let \(P = g - \xi\otimes\xi\) be the
projection onto \(\xi^\perp\). For \(Y\) symmetric and supported on
\(\xi^\perp\), write \(\mathrm{adj}_2Y = (\mathrm{tr}\,Y)P - Y\), the
adjugate of \(Y\) as a \(2\times2\) matrix on the plane. It is an
involution of \(\mathrm{Sym}^2(\xi^\perp)\). Put \[Q_\xi = PKP,\] the
compression of \(K\) to \(\xi^\perp\). Every
\(h \in \mathrm{Sym}^2T^*_p\) splits uniquely as
\(h = PhP + \xi\odot v\), with
\(\xi\odot v = \tfrac12(\xi\otimes v + v\otimes\xi)\).

\textbf{Lemma 4.1 (the three factors).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\sigma_2(D\mathbb M)(\xi)h = -\tfrac12\,\mathrm{adj}_2(PhP)\). It
  vanishes on \(\{\xi\odot v\}\) and maps \(\mathrm{Sym}^2(\xi^\perp)\)
  bijectively to itself.
\item
  For every symmetric \(K\),
  \[D\,\mathrm{adj}_K(X) = KX + XK - \sigma_1X - (\mathrm{tr}\,X)K + (\sigma_1\,\mathrm{tr}\,X - \mathrm{tr}\,KX)\,g,\]
  and \(D\,\mathrm{adj}_K(\xi\otimes\xi) = \mathrm{adj}_2(Q_\xi)\).
\item
  On symmetric \(L\), \(\xi\wedge L = 0\) iff
  \(L \in \mathrm{span}\{\xi\otimes\xi\}\).
\end{enumerate}

\emph{Proof.} (1) The linearised Ricci tensor has symbol
\(\tfrac12\big(\xi\otimes h\xi + h\xi\otimes\xi - h - (\mathrm{tr}\,h)\,\xi\otimes\xi\big)\),
and the linearised scalar curvature has symbol
\(h(\xi,\xi) - \mathrm{tr}\,h\). Substituting \(h = \xi\odot v\) gives
zero for both. For \(h = Y\) supported on \(\xi^\perp\) we have
\(h\xi = 0\), and the symbol of \(G\) is
\(-\tfrac12Y - \tfrac12(\mathrm{tr}\,Y)\,\xi\otimes\xi + \tfrac12(\mathrm{tr}\,Y)\,g = \tfrac12\,\mathrm{adj}_2Y\),
and \(\mathbb M = -G\) gives the sign. Bijectivity holds because
\(\mathrm{adj}_2\) is an involution.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Differentiate \(\mathrm{adj}\,K = K^2 - \sigma_1K + \sigma_2g\). In a
  frame with \(\xi = e_1\) and
  \(K = \begin{pmatrix}k_{11} & k^{\mathsf T}\\ k & Q\end{pmatrix}\),
  the first row and column of \(D\,\mathrm{adj}_K(e_1\otimes e_1)\)
  vanish, and the lower block is
  \((\sigma_1 - k_{11})\mathrm{Id} - Q = \mathrm{adj}_2Q\).
\item
  Contracting \(\xi_aL_{bc} = \xi_bL_{ac}\) with \(\xi^a\) gives
  \(L = \xi\otimes w\), and symmetry forces \(w \parallel \xi\).
  \(\square\)
\end{enumerate}

\textbf{Theorem B (the symbol).} \emph{Let \(g \in \mathcal U\),
\(p \in \Sigma\), \(K = \tilde K(g)(p)\) and \(\xi \neq 0\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\sigma(\xi)\) has rank exactly 2, and}
  \[\ker\sigma(\xi) = \{\xi\odot v : v \in T^*_p\} \oplus \mathrm{span}\{Q_\xi\},\]
  \emph{a space of dimension 4.}
\item
  \emph{Let \(T_1 = \sigma_1g - K\) be the first Newton tensor. On
  \(TT_\xi = \{h : h\xi = 0,\ \mathrm{tr}\,h = 0\}\), \(\sigma(\xi)\) is
  injective iff \(\xi^{\mathsf T}T_1\xi \neq 0\).}
\item
  \emph{\(Q_\xi\) is a multiple of \(P\) iff \(K\vert_{\xi^\perp}\) is a
  multiple of the identity. This holds for every \(\xi\) iff
  \(K \propto g\).}
\end{enumerate}

\emph{Proof.} (1) By Lemma 4.1(1) the first factor has kernel
\(\{\xi\odot v\}\) and image \(\mathrm{Sym}^2(\xi^\perp)\), of dimension
3. The middle factor is invertible because \(\det K \neq 0\) (§2.4). By
Lemma 4.1(2) its inverse carries
\(\mathrm{adj}_2(Q_\xi) \in \mathrm{Sym}^2(\xi^\perp)\) to
\(\xi\otimes\xi\). By Lemma 4.1(3) that is the only direction the last
factor kills. So the rank is \(3 - 1 = 2\). The kernel is the set of
\(h\) with
\(\mathrm{adj}_2(PhP) \in \mathrm{span}\{\mathrm{adj}_2Q_\xi\}\), that
is, \(PhP \in \mathrm{span}\{Q_\xi\}\). Finally \(Q_\xi \neq 0\), since
\(Q_\xi = 0\) would make \(K = \xi\odot w\), of rank at most 2.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  A kernel element is \(h = cQ_\xi + \xi\odot v\). Since
  \(Q_\xi\xi = 0\), transversality gives
  \(\tfrac12\big((v\cdot\xi)\xi + v\big) = 0\), so \(v = 0\). Then
  \(h = cQ_\xi\) is trace-free iff \(c\,\mathrm{tr}\,Q_\xi = 0\), and
  \(\mathrm{tr}\,Q_\xi = \sigma_1 - K(\xi,\xi) = \xi^{\mathsf T}T_1\xi\).
\item
  If \(K\vert_{\xi^\perp}\) is scalar for every \(\xi\), then for every
  orthonormal pair \(u, w\) (take \(\xi \perp u, w\))
  \(K(u,u) = K(w,w)\) and \(K(u,w) = 0\). \(\square\)
\end{enumerate}

\emph{Attribution and checks.} The proof of (1) through Lemma 4.1 is the
one given by an independent machine-assisted audit (October 2026). The
same audit gave the trace form of (2), with the exact counterexample
below, and (3). Earlier versions had established (1) only at sample
shape operators, and had claimed (2) without the condition. The formula
for \(D\,\mathrm{adj}_K\) shows that Lemma 4.1(2) is a polynomial
identity, valid for every symmetric \(K\). Lemma 4.1 is checked
symbolically; rank and kernel exactly at twelve random rational \(K\),
definite and indefinite; the TT statement, in floating point, on random
\(K\) and at null covectors of \(T_1\) (\texttt{test\_325} P1--P2,
\texttt{test\_326} P1). The kernel is checked again, exactly, in
\texttt{test\_332} P3. The formula (4.1) itself is checked against the
full nonlinear operator: at a point of a metric with \(g(0) = 1\), the
linearisation of \(F\) on \(h = ((\xi\cdot x)^3/6)\,h_0\) is
\(\sigma(\xi)h_0\) exactly, on both branches (\texttt{test\_335} P5).

\textbf{Corollary 4.2 (the kernel is the immersions'; slices).}
\emph{Let \(g \in \mathcal U\), \(K = \tilde K(g)(p)\) and
\(\xi \neq 0\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\ker\sigma(\xi) = \{\xi\odot v\}\oplus\mathrm{span}\{K\}\).
  This is the symbol at \(\xi\) of the linearised immersions
  \(h = \mathcal L_Xg - 2\varphi K\), with \(X\) counted one order above
  \(\varphi\). At a realizable metric these are the actual first-order
  deformations. So the symbol sequence
  \((X, \varphi) \mapsto h \mapsto \sigma(\xi)h\) is exact at \(h\), at
  every \(\xi\) and every nondegenerate \(K\), on both branches. In
  particular \(F\) is nowhere elliptic modulo diffeomorphisms alone: its
  symbol kills one direction more, the normal variation.}
\item
  \emph{\(\sigma(\xi)\) is injective on every complement of its kernel.
  The space \(S_\xi = \{h : h\xi = 0,\ \langle h, Q_\xi\rangle = 0\}\)
  is one, at every \(\xi\). When \(h\xi = 0\),
  \(\langle h, K\rangle = \langle h, Q_\xi\rangle\), so \(S_\xi\) is the
  symbol of the conditions \(\mathrm{div}\,h = 0\),
  \(\langle h, \tilde K\rangle = 0\). At an umbilic point it is
  \(TT_\xi\).}
\item
  \emph{\(TT_\xi\) is a complement iff \(\xi^{\mathsf T}T_1\xi \neq 0\)
  (Theorem B(2)). Call \(g\) \textbf{TT-admissible} at \(p\) if this
  holds for every \(\xi \neq 0\), that is, if \(T_1\) is definite at
  \(p\). With principal values \(k_1 \leq k_2 \leq k_3\), the
  eigenvalues of \(T_1\) are the pairwise sums \(k_i + k_j\), so:}

  \begin{itemize}
  \tightlist
  \item
    \emph{a TT-characteristic covector exists iff
    \(k_1 + k_2 \leq 0 \leq k_2 + k_3\);}
  \item
    \emph{the convex branch is TT-admissible everywhere;}
  \item
    \emph{on the indefinite branch, TT-admissibility holds exactly where
    \(k_1 + k_2\) and \(k_2 + k_3\) have the same sign.}
  \end{itemize}
\end{enumerate}

\emph{Proof.} (1) \(K - Q_\xi = \xi\odot w\) with
\(w = 2K\xi - K(\xi,\xi)\,\xi\), so the kernel of Theorem B(1) is
\(\{\xi\odot v\} + \mathrm{span}\{K\}\). The sum is direct because \(K\)
has rank 3 and \(\xi\odot v\) has rank at most 2. The symbol of
\(\mathcal L_Xg\) at \(\xi\) is a multiple of \(\xi\odot\hat X\), and
\(-2\varphi K\) is of order zero in \(\varphi\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  A kernel element in \(S_\xi\) is \(h = cQ_\xi + \xi\odot v\) with
  \(h\xi = 0\), so \(v = 0\) as in the proof of Theorem B(2). Then
  \(c\lvert Q_\xi\rvert^2 = 0\), and \(Q_\xi \neq 0\). \(S_\xi\) has
  dimension \(3 - 1 = 2\), the codimension of the kernel.
\item
  is Theorem B(2) and the eigenvalues of \(T_1\). \(\square\)
\end{enumerate}

The existence criterion in (3) is the audit's. Examples:

\begin{itemize}
\tightlist
\item
  \(K = \mathrm{diag}(2,2,-1)\) has \(T_1 = \mathrm{diag}(1,1,4)\), so
  it is TT-admissible.
\item
  The Flamm hypersurface (Example 3.3) is TT-admissible everywhere.
\item
  \(K = \mathrm{diag}(2,3,-3)\) has \(T_1 = \mathrm{diag}(0,-1,5)\), so
  it is not. At \(\xi = e_1\) the TT tensor
  \(h = \mathrm{diag}(0,1,-1) = \tfrac13Q_{e_1}\) satisfies
  \(\sigma(e_1)h = 0\) exactly, while \(\sigma(e_1)\) is injective on
  \(S_{e_1}\) (\texttt{test\_332} P3).
\end{itemize}

\textbf{Corollary 4.2a (nonnegative scalar curvature forces
TT-admissibility).} \emph{Let \(g \in \mathcal U\) with scalar curvature
\(R \ge 0\) at \(p\). Then \(T_1 = \sigma_1g - K\) is definite at \(p\),
so \(g\) is TT-admissible at \(p\) on both branches.}

\emph{Proof.} Replacing \(K\) by \(-K\) negates \(T_1\) and leaves
\(R = 2\sigma_2(K)\) unchanged, so take \(\det K > 0\). On the convex
branch \(K > 0\) and \(T_1 > 0\). On the indefinite branch
\(K = \mathrm{diag}(-a, -b, c)\) with \(a, b, c > 0\); then
\(R = 2(ab - c(a + b)) \ge 0\) gives \(c \le ab/(a + b) < \min(a, b)\),
so the eigenvalues \(c - b\), \(c - a\) and \(-(a + b)\) of \(T_1\) are
all negative. \(\square\)

The exact TT-admissibility condition on the indefinite branch,
\(c < \min(a, b)\), is strictly weaker than \(R \ge 0\):
\(\mathrm{diag}(-3, -2, \tfrac32)\) has \(R = -3 < 0\) yet
\(T_1 = \mathrm{diag}(-\tfrac12, -\tfrac32, -5)\) definite, while
\(\mathrm{diag}(2, 3, -3)\) has \(R = -18\) and \(T_1\) indefinite
(\texttt{test\_666} P1--P4; on static time-symmetric slices with
nonnegative density, \(R = 16\pi G\rho \ge 0\), every point of
\(\mathcal U\) --- the Flamm funnel and every static spherical slice off
its seam --- is TT-admissible).

\textbf{Remark 4.3 (what a TT-characteristic covector is).}
\(\xi^{\mathsf T}T_1\xi = \mathrm{tr}(K\vert_{\xi^\perp})\). So \(\xi\)
is TT-characteristic iff the second fundamental form restricted to the
plane \(\xi^\perp\) is trace-free: the normal curvatures in any two
orthonormal directions of that plane sum to zero. When \(T_1\) is
positive definite, the hypersurface is \emph{2-convex} in the sense of
Huisken and Sinestrari (2009). So TT-admissibility is 2-convexity for
one of the two orientations. It is a property of the slice, not of
\(F\): at a TT-characteristic covector the kernel direction \(Q_\xi\)
happens to be trace-free.

\textbf{Remark 4.4 (the York reading).} At each \(\xi\),
\(\mathrm{Sym}^2T^*_p = TT_\xi\oplus\{\xi\odot v\}\oplus\mathrm{span}\{P\}\),
with dimensions \(2 + 3 + 1\): York's decomposition (York 1973) at the
level of symbols. The kernel of \(\sigma(\xi)\) is the gauge part plus
\(Q_\xi\).

\begin{itemize}
\tightlist
\item
  At an umbilic point \(Q_\xi\) is a multiple of \(P\). The kernel is
  then gauge plus conformal, and the image is \(\sigma(TT_\xi)\). This
  is the situation at the round sphere (§6).
\item
  Off umbilics the fourth kernel direction turns with \(K\), and
  \(S_\xi\) turns with it. \(TT_\xi\) remains a complement exactly when
  \(\xi\) is not TT-characteristic.
\end{itemize}

\textbf{Remark 4.5 (what the slices are used for).} Meagreness (§5) uses
only that \(\sigma \neq 0\), and holds on both branches whatever \(T_1\)
does. The round-sphere analysis (§6) works on TT, which serves there.
Neither \(TT_\xi\) nor \(S_\xi\) is a subbundle as \(\xi\) varies, so
neither gives an estimate by itself; §6 repairs this at \(\gamma\) by
augmenting the operator. Off umbilics the natural gauge is
\(\mathrm{div}\,h = 0\), \(\langle h, \tilde K\rangle = 0\), whose
symbol is \(S_\xi\) at every covector (§13, problem 4).

\hypertarget{four-identities-five-conditions-and-cartans-test}{%
\subsubsection{4.2 Four identities, five conditions, and Cartan's
test}\label{four-identities-five-conditions-and-cartans-test}}

\textbf{Lemma 4.6 (identities of the Codazzi tensor).} \emph{Let \(K\)
be a symmetric \(C^2\) tensor on a Riemannian three-manifold and
\(C = \mathrm{Cod}\,K\), \(C_{abc} = \nabla_aK_{bc} - \nabla_bK_{ac}\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(C_{abc} + C_{bca} + C_{cab} = 0\).}
\item
  \emph{\(\nabla^a(\mathrm{adj}\,K)_{ab} = B_b(C)\), where
  \(B_b(C) := K^c{}_b\,C^a{}_{ca} - \sigma_1\,C^a{}_{ba} + K^{ac}C_{abc}\).}
\item
  \emph{\(\sum_{\mathrm{cyc}(d,a,b)}\nabla_dC_{abc} = -\big(R^e{}_{cda}K_{be} + R^e{}_{cab}K_{de} + R^e{}_{cbd}K_{ae}\big)\).
  The right-hand side vanishes when
  \(R_{ecda} = K_{ed}K_{ca} - K_{ea}K_{cd}\).}
\end{enumerate}

\emph{Proof.} (1) The six terms cancel in pairs by the symmetry of
\(K\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Write \(K_{ab;c} = \nabla_cK_{ab}\). From
  \(\mathrm{adj}\,K = K^2 - \sigma_1K + \sigma_2g\) and
  \(\nabla_b\sigma_2 = \sigma_1\sigma_{1;b} - K^{cd}K_{cd;b}\),
  \[\nabla^a(\mathrm{adj}\,K)_{ab} = \sigma_1(\sigma_{1;b} - K^a{}_{b;a}) + K^c{}_b(K^a{}_{c;a} - \sigma_{1;c}) + K^{ac}(K_{cb;a} - K_{ac;b}).\]
  The three brackets are \(-C^a{}_{ba}\), \(C^a{}_{ca}\) and
  \(C_{abc}\).
\item
  The cyclic sum is
  \([\nabla_d, \nabla_a]K_{bc} + [\nabla_a, \nabla_b]K_{dc} + [\nabla_b, \nabla_d]K_{ac}\).
  The Ricci identity expands each commutator into two curvature terms,
  and the terms of the form \(R^e{}_{bda}K_{ec}\) cancel by the first
  Bianchi identity. With Gauss's curvature, the remaining sum is
  \[(K^2)_{bd}K_{ca} - (K^2)_{ba}K_{cd} + (K^2)_{da}K_{cb} - (K^2)_{db}K_{ca} + (K^2)_{ab}K_{cd} - (K^2)_{ad}K_{cb} = 0. \qquad\square\]
\end{enumerate}

Part (2) is the defect form of the classical fact that the Newton
tensors of a Codazzi tensor are divergence-free (Reilly 1973).

\textbf{Theorem C (the count, and involutivity).} \emph{Let
\(g \in \mathcal U\), \(p \in \Sigma\) and \(K = \tilde K(g)(p)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{(Identities.) \(F(g)\) satisfies, identically in \(g\):}

  \begin{itemize}
  \tightlist
  \item
    \emph{the cyclic identity;}
  \item
    \emph{\(B(F(g)) = 0\), with \(B\) formed from \(\tilde K\), since
    \(\nabla^a(\mathrm{adj}\,\tilde K)_{ab} = \nabla^a\mathbb M_{ab} = -\nabla^aG_{ab} = 0\);}
  \item
    \emph{the first-order identity
    \(\sum_{\mathrm{cyc}}\nabla_dF_{abc} = 0\), since \((g, \tilde K)\)
    satisfies Gauss.}
  \end{itemize}
\item
  \emph{(Five conditions.) At every point, the four algebraic identities
  are independent, and they span the left null space of the order-3
  symbol map
  \(\tau_3 : S^3T^*_p\otimes\mathrm{Sym}^2 \to \Lambda^2\otimes T^*\),
  which has rank 5. So \(F = 0\) imposes exactly five conditions per
  point. That is two more than the three a metric has modulo
  diffeomorphisms.}
\item
  \emph{(Cartan's test.) Let \(g_q = \ker\tau_q\), and let \(g_{q,k}\)
  be its elements independent of the first \(k\) coordinates of any
  orthonormal frame. Then \(g_q = M_K^q\), the symbols of the linearised
  immersions defined below, and:}

  \begin{itemize}
  \tightlist
  \item
    \emph{\(\dim g_3 = 55\), \(\dim g_{3,1} = 19\),
    \(\dim g_{3,2} = 4\);}
  \item
    \emph{the prolonged symbol \(\tau_4\) has rank 12;}
  \item
    \emph{\(\dim g_4 = 78 = 55 + 19 + 4\).}
  \end{itemize}

  \emph{Cartan's inequality
  \(\dim g_4 \leq \dim g_3 + \dim g_{3,1} + \dim g_{3,2}\) therefore
  holds with equality, and \(g_3\) is involutive. The left null space of
  \(\tau_4\) has dimension 15. It is spanned by the twelve prolongations
  of the algebraic identities and the three functionals \(\xi\wedge C\),
  which are the symbol of the first-order identity in (1).}
\item
  \emph{(Involutivity.) By (1), every relation among the equations at
  the first prolongation is an exact identity, so the prolongation adds
  no integrability condition. With (3), the system \(F = 0\) is
  involutive at \(p\) (Goldschmidt 1967; see Bryant et al.~1991 and
  Seiler 2010 for Cartan's test). Its last Cartan character is
  \(\dim g_{3,2} = 4\). For real-analytic data, its general local
  solution therefore depends on four functions of three variables
  (Cartan--Kähler).}
\end{enumerate}

\emph{Proof of (2).} By Lemma 4.6 the four functionals annihilate the
image of \(\tau_3\), so its rank is at most 5 once they are independent.
In a principal frame of \(K\) their \(4\times4\) minors include
\(\pm k_1k_2k_3\), so they are independent wherever \(\det K \neq 0\).
The image of \(\tau_3\) contains the images of \(\sigma(e_1)\),
\(\sigma(e_2)\) and \(\sigma(e_3)\), and a \(5\times5\) minor of these
is a nonzero rational multiple of a monomial in \(k_1, k_2, k_3\)
(\texttt{test\_332} P1). So the rank is exactly 5 at every nondegenerate
\(K\). \(\square\)

\emph{Proof of (3).} Regard \(g_q\) as homogeneous polynomial tensors of
degree \(q\) in \(x\), annihilated by the constant-coefficient operator
\(\sigma(\partial) = \mathrm{Cod}_\partial\circ A_K^{-1}\circ E\), where
\(E = \sigma_2(D\mathbb M)(\partial)\) is the linearised negative
Einstein operator of flat space and \(A_K = D\,\mathrm{adj}_K\).

\emph{The immersions lie in \(g_q\).} By Theorem B, \(\sigma(\xi)\)
kills \(\xi\odot v\) and \(K\) itself for every \(\xi\) (\(K - Q_\xi\)
is of the form \(\xi\odot w\)). Hence \(g_q\) contains
\[M_K^q = \{\partial\odot\omega + \varphi K : \omega\ \text{a homogeneous 1-form of degree } q+1,\ \varphi\ \text{homogeneous of degree } q\}.\]
These are the symbols of the linearised immersions
\(\delta x = X + \varphi N\), which change the metric by
\(h = \mathcal L_Xg - 2\varphi K\).

The map \((\omega, \varphi) \mapsto \partial\odot\omega + \varphi K\) is
injective for \(q \geq 2\). Suppose
\(\partial\odot\omega = -\varphi K\). The linearised curvature of the
left side vanishes, so, at the level of constant-coefficient symbols,
the Kulkarni--Nomizu product
\(\partial^2\varphi \mathbin{\bar\wedge} K\) vanishes. In dimension
three, \(A \mapsto A \mathbin{\bar\wedge} K\) has determinant
\(2(\det K)^2\) on \(\mathrm{Sym}^2\) (\texttt{test\_326} P4), so
\(\partial^2\varphi = 0\), and \(\varphi = 0\) by homogeneity. Then
\(\omega\) is a Killing form of degree at least 3, hence zero. So
\[\dim M_K^q = 3\dim S^{q+1} + \dim S^q = (q+2)(2q+5),\] which is
\(55, 78, 105, 136, \ldots\) for \(q = 3, 4, 5, 6, \ldots\).

\emph{Nothing else lies in \(g_q\).} Two identities do the work. First,
by Lemma 4.1(1)--(2),
\(\sigma_2(D\mathbb M)(\xi)K = -\tfrac12A_K(\xi\otimes\xi)\) for every
\(\xi\) (\texttt{test\_354} P1), so \(E(fK) = -\tfrac12A_K(\nabla^2f)\)
for every polynomial \(f\). Second, in dimension three \(E(S) = 0\) iff
the linearised curvature of \(S\) vanishes, iff
\(S = \partial\odot\omega\) (Saint-Venant; on polynomials there is no
topology). For homogeneous \(S\) of degree \(q \geq 1\) one can take
\(\omega = \tfrac2qSx - \nabla(x^{\mathsf T}Sx)/q(q+1)\).

Let \(h \in g_q\) with \(q \geq 2\), and put \(L = A_K^{-1}E(h)\),
symmetric and homogeneous of degree \(q - 2\). Since
\(\sigma(\partial)h = \mathrm{Cod}_\partial L = 0\),
\(\partial_aL_{bc} = \partial_bL_{ac}\), so \(L\) is a Hessian:
\(L = \nabla^2f\) with \(f = x^{\mathsf T}Lx/q(q-1)\). Then
\(E(h + 2fK) = A_KL - A_K\nabla^2f = 0\), so
\(h + 2fK = \partial\odot\omega\) and
\(h = \partial\odot\omega + \varphi K\) with \(\varphi = -2f\). So
\(g_q = M_K^q\) at every nondegenerate \(K\), and \(\dim g_3 = 55\),
\(\dim g_4 = 78\).

\emph{Flags.} Let \(q \geq 3\) and let \(h \in g_q\) be independent of
\(x_i\). Then so is \(L\), so \(\nabla^2(\partial_if) = 0\), and
\(\partial_if\), homogeneous of degree \(q - 1 \geq 2\), vanishes. So
\(h + 2fK\) is independent of \(x_i\), hence
\(\partial\odot(\partial_i\omega) = 0\), and \(\partial_i\omega\) is a
Killing form of degree \(q \geq 3\), hence zero. The same holds for each
excluded coordinate, in any orthonormal frame. So \(g_{q,k}\) is
\(M_K^q\) with \(\omega\) and \(\varphi\) independent of the first \(k\)
coordinates:
\[\dim g_{3,1} = 3\dim S^4(\mathbb R^2) + \dim S^3(\mathbb R^2) = 19, \qquad \dim g_{3,2} = 3\dim S^4(\mathbb R) + \dim S^3(\mathbb R) = 4.\]
Then \(78 = 55 + 19 + 4\), and \(\mathrm{rank}\,\tau_4 = 90 - 78 = 12\).

\emph{The fifteen functionals.} The target of \(\tau_4\) has dimension
27, so its left null space has dimension 15. It contains the twelve
first derivatives of the four algebraic identities and the three
functionals \(\xi\wedge C\) (Lemma 4.6). They are independent at every
nondegenerate \(K\). Write \(C_{abc} = \epsilon_{abi}Z_{ic}\). The four
algebraic identities are independent, by (2), and cut out a
five-dimensional fibre, which in a principal frame is
\(\mathrm{tr}\,Z = 0\), \(KZ\) symmetric. So their twelve derivatives
are independent. The symbol of the cyclic identity is, up to a nonzero
factor, the divergence of \(Z\). On derivatives \(\eta\otimes Z_0\) with
\(Z_0 = \mathrm{diag}(1, 1, -2)\), which lies in the fibre, it gives
\(\eta^{\mathsf T}Z_0\), which ranges over all of \(\mathbb R^3\). So
the three are independent of the twelve, and the fifteen span the left
null space.

\emph{Attribution and checks.} This proof of (3) at every \(K\) is an
independent machine-assisted review's (Appendix V). Before it, the
dimensions were established by exact computation at sixteen shape
operators, each in an exact rational frame: several generic ones, on
both branches; the umbilic one, which is the round sphere's; two equal
eigenvalues, on both branches; the TT-characteristic
\(\mathrm{diag}(2,3,-3)\); the boundary case \(k_1 + k_2 = 0\); and a
near-degenerate one. Those computations are now checks: ranks modulo
\(2^{31} - 1\), squeezed against the lower bound
\(\dim g_q \geq \dim M_K^q\), give the dimensions over \(\mathbb Q\) for
\(q \leq 5\) at all sixteen (\texttt{test\_332} P2), and, in floating
point, for \(q \leq 9\) at two of them (\texttt{test\_325} P3--P5,
\texttt{test\_326} P2--P3); the flag bounds are \texttt{test\_344} P4.
The two identities, the reconstruction of every element of \(g_3\) as
\(\partial\odot\omega + \varphi K\), the dimensions at three further
shape operators in non-principal frames, and the rank of the fifteen
functionals are \texttt{test\_354} P1--P4.

\emph{The hypotheses of (4).} Goldschmidt's criterion needs locally
constant ranks, a surjective first prolongation and an involutive
symbol. At every point of \(\mathcal U\):

\begin{itemize}
\tightlist
\item
  The ranks of \(\tau_3\), \(\tau_4\) and the flag restrictions are the
  same at every nondegenerate \(K\), by (2) and (3). So \(g_3\), \(g_4\)
  and the \(g_{3,k}\) are vector bundles. Since \(\tau_3\) has rank 5 on
  all of \(\mathcal U\), by (2), \(\mathcal R_3 = \{j^3g : F(g) = 0\}\)
  is a submanifold of codimension 5 there.
\item
  The fifteen functionals of (3) span the left null space of \(\tau_4\).
\item
  Each is the symbol of an identity that \(F(g)\) satisfies for
  \textbf{every} metric on \(\mathcal U\), not only on solutions: the
  four algebraic identities of Lemma 4.6, their twelve first
  derivatives, and the cyclic identity
  \(\sum_{\mathrm{cyc}(d,a,b)}\nabla_dF_{abc} = 0\). The last holds
  because \(\tilde K\) satisfies the Gauss equation identically (Theorem
  A(2)), so the curvature term of Lemma 4.6(3) vanishes. The identities
  are linear in \((F, \nabla F)\), with coefficients in the jet of
  \(g\). On \(\mathcal R_3\), where \(F = 0\), the functionals therefore
  annihilate the lower-order part of each prolonged equation. So
  \(\mathcal R_4 \to \mathcal R_3\) is onto, and the curvature map of
  the criterion vanishes.
\end{itemize}

With the involutivity of \(g_3\) from (3), Goldschmidt's theorem gives
(4).

At every nondegenerate \(K\), then, the formal solutions of the symbol
are exactly the linearised immersions, and the count of Theorem C is the
count of immersions: three functions for the tangential part and one for
the normal displacement. The joint kernel of \(\sigma(\xi)\) over all
\(\xi\) is \(\mathrm{span}\{K\}\), the normal direction
\(\delta g = -2\varphi K\) (\texttt{test\_325} P5). The identities of
Lemma 4.6 are checked exactly at a curved point (\texttt{test\_325} P6).

\textbf{Remark 4.7 (earlier counts).} An earlier version reported
\(\mathrm{rank}\,\tau_4 = 15\) and Cartan characters \((2,2,1)\). The
first came from a multiplicity factor in the prolongation that jet
coordinates do not carry. The second stacked single covectors instead of
restricting to a flag. Both numbers are wrong: the characters are
\((36, 15, 4)\). The conclusion drawn from them, that \(F = 0\) is
involutive, is right, and is proved by (3)--(4) (Appendix C).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{meagreness}{%
\subsection{5. Meagreness}\label{meagreness}}

\textbf{Theorem D.} \emph{Let \(\Sigma\) be closed, \(k \geq 3\),
\(\alpha \in (0,1)\), and
\(\mathcal Z = \{g \in \mathcal U^{k,\alpha} : F(g) = 0\}\). Then
\(\mathcal Z\) is closed in \(\mathcal U^{k,\alpha}\) and has empty
interior. Hence it is nowhere dense, and meagre, in
\(\mathcal U^{k,\alpha}\) and in the space of all \(C^{k,\alpha}\)
metrics. This holds on both branches.}

\emph{Proof.} \(F\) is continuous, so \(\mathcal Z\) is closed in
\(\mathcal U^{k,\alpha}\).

\emph{\(DF_g \neq 0\) at every \(g \in \mathcal U^{k,\alpha}\).} Fix
\(p\) and \(\xi\) with \(\sigma(\xi) \neq 0\) (Theorem B), and
\(h_0 \in \mathrm{Sym}^2T^*_p\) with \(\sigma(\xi)h_0 \neq 0\). Choose a
cutoff \(\chi\) near \(p\) and a function \(f\) with \(df(p) = \xi\),
and set \(h_\lambda = \chi\cos(\lambda f)\,h_0\), with \(h_0\) extended
smoothly. The terms of \(DF_g(h_\lambda)\) cubic in \(\lambda\) come
only from the principal part, and equal
\(\lambda^3\chi\sin(\lambda f)\,\sigma(df)h_0\). All other terms are
\(O(\lambda^2)\). So \(DF_g(h_\lambda) \neq 0\) for large \(\lambda\).

If \(\mathcal Z\) contained an open set \(B\), then \(F \equiv 0\) on
\(B\) would give \(DF_g = 0\) for \(g \in B\), a contradiction.

\(\mathcal Z\) is closed in \(\mathcal U^{k,\alpha}\) with empty
interior there. \(\mathcal U^{k,\alpha}\) is open in the space of all
\(C^{k,\alpha}\) metrics, since \(\Sigma\) is compact and
\(\det\mathbb M\) depends continuously on \(g\) in \(C^2\). Let
\(\overline{\mathcal Z}\) be the closure of \(\mathcal Z\) in the full
space, and suppose that a nonempty open set \(V\) lies in
\(\overline{\mathcal Z}\). Then \(V\) meets
\(\mathcal Z \subset \mathcal U^{k,\alpha}\), so
\(V\cap\mathcal U^{k,\alpha}\) is a nonempty open subset of
\(\mathcal U^{k,\alpha}\) contained in
\(\overline{\mathcal Z}\cap\mathcal U^{k,\alpha} = \mathcal Z\), a
contradiction. So \(\overline{\mathcal Z}\) has empty interior.
\(\square\)

\emph{Attribution.} This proof is the audit's, with the last step as a
second independent read gave it. It replaces two earlier arguments. The
first was local to the round sphere and used a lower bound for \(DF\) on
TT tensors. The second appealed to a cokernel, which is not a proof: the
zero map has a cokernel and vanishes everywhere. The audit also gave a
one-direction proof at \(\gamma\) that needs only \(DF_\gamma h \neq 0\)
for one \(h\). The step the proof uses, that the third-order part of
\(DF_g\) is the symbol (4.1), is checked against the full nonlinear
operator on both branches (\texttt{test\_335} P5).

\textbf{Remarks 5.1.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Category, not measure.} The statement is about Baire category
  in a Banach space. There is no canonical measure on metrics, and none
  is used.
\item
  \textbf{Nothing outside \(\mathcal U\).} Metrics with
  \(\det\mathbb M = 0\) somewhere, realizable or not, are not covered.
  Section 8 treats that locus.
\item
  \textbf{No ellipticity used.} Theorem D holds wherever
  \(\sigma \neq 0\), which is all of \(\mathcal U\), on the
  TT-characteristic set included.
\item
  \textbf{Meagre is compatible with connected.} A line in the plane is
  nowhere dense and connected. The realizable metrics on the convex
  branch of \(S^3\) form a path-connected, contractible set (the
  companion paper). Theorem C says how large the realizable set is
  locally: the immersions, four functions of three variables, against
  six for all metrics.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-round-sphere}{%
\subsection{6. The round sphere}\label{the-round-sphere}}

Let \(\gamma\) be the unit round metric on \(S^3\). Then
\(\mathbb M(\gamma) = \mathrm{Id}\), \(\tilde K(\gamma) = \gamma\) (the
unit sphere with outward normal), and \(T_1 = 2\gamma\) is definite, so
the TT slice serves at every point (Corollary 4.2). We use York's
\(L^2\)-orthogonal decomposition (York 1973)
\[\mathrm{Sym}^2T^*S^3 = TT \oplus \{\mathcal L_X\gamma - \tfrac23(\mathrm{div}\,X)\gamma\} \oplus C^\infty(S^3)\,\gamma, \tag{6.1}\]
and the TT spectrum of §2.6: at level \(n \geq 3\),
\(-\Delta = n^2 - 3\) with multiplicity \(2(n^2 - 4)\). On \(S^3\) the
rough Laplacian preserves TT.

\textbf{Theorem E (the linearisation at the round sphere).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Kernel.) \(DF_\gamma(2u\gamma) = 0\) for every function \(u\),
  and \(DF_\gamma(\mathcal L_X\gamma) = 0\) for every vector field
  \(X\). The kernel is exactly}
  \[\ker DF_\gamma = \{2u\gamma\} + \{\mathcal L_X\gamma\}.\] \emph{The
  sum is not direct. The intersection is \(\{2u\gamma : u\) a first
  harmonic\(\}\), and for a first harmonic \(f\),
  \(\mathcal L_{\nabla f}\gamma = -2f\gamma\).}
\item
  \emph{(Factorisation.) On TT tensors,
  \(DF_\gamma = \mathrm{Cod}\circ\tfrac12(-\Delta + 2)\).}
\item
  \emph{(No TT Codazzi tensors.) If \(h\) is TT and
  \(\mathrm{Cod}\,h = 0\), then \(h = 0\).}
\item
  \emph{(The \(L^2\) identity.) For TT \(h\),
  \(\lVert\mathrm{Cod}\,h\rVert^2 = 2\lVert\nabla h\rVert^2 + 6\lVert h\rVert^2\).
  Hence}
  \[\lVert DF_\gamma h\rVert^2 = \tfrac12\big\langle h,\ (-\Delta + 3)(-\Delta + 2)^2h\big\rangle.\]
  \emph{At level \(n\) the factor is \(\tfrac12\big(n(n^2 - 1)\big)^2\).
  So \(\lVert DF_\gamma h\rVert^2 \geq 288\,\lVert h\rVert^2\) on TT,
  with equality exactly on level 3.}
\item
  \emph{(Closed range.) For \(k \geq 3\) and \(\alpha \in (0,1)\),
  \(DF_\gamma\vert_{TT} : C^{k,\alpha} \to C^{k-3,\alpha}\) is bounded
  below, with closed, complemented range.}
\end{enumerate}

\emph{Proof.} (1) The radial graphs \(x = (1 + u)\hat n\) have induced
metric \((1 + u)^2\gamma + du\otimes du\) exactly, because
\(\hat n\cdot d\hat n = 0\). So \(F\) vanishes along them, and
differentiating at \(u = 0\) gives \(DF_\gamma(2u\gamma) = 0\).
Naturality, \(F(\phi^*g) = \phi^*F(g)\), gives the Lie statement.

For the intersection, suppose \(2u\gamma = \mathcal L_X\gamma\). Then
\(X\) is a conformal Killing field. On \(S^3\) these are the Killing
fields plus the gradients of first harmonics, so \(u = 0\) or \(u = -f\)
with \(f\) a first harmonic. Obata's identity \(\nabla^2f = -f\gamma\)
gives \(\mathcal L_{\nabla f}\gamma = 2\nabla^2f = -2f\gamma\).

That the kernel is no larger follows from (6.1), (2) and (3).
\(DF_\gamma\) kills the last two summands of (6.1) by what was just
shown, and is injective on TT.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Three ingredients, for TT \(h\).
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \emph{The commutator.} On the unit sphere
  \(R^e{}_{bda} = \delta^e{}_d\gamma_{ba} - \delta^e{}_a\gamma_{bd}\),
  so for trace-free \(h\),
  \(\gamma^{cd}[\nabla_d, \nabla_a]h_{bc} = 3h_{ab}\). With
  \(\nabla^ch_{bc} = 0\) this gives
  \(\nabla^c\nabla_ah_{bc} = 3h_{ab}\).
\item
  \emph{The curvature variation.} As \((0,2)\) tensors,
  \(\delta\mathrm{Ric} = \tfrac12\Delta_Lh = 3h - \tfrac12\Delta h\),
  since the Lichnerowicz Laplacian on TT tensors at the unit \(S^3\) is
  \(\Delta_L = -\Delta + 6\); and \(\delta R = 0\). So
  \(\delta G = \delta\mathrm{Ric} - \tfrac12(\delta R)\gamma - \tfrac12R(\gamma)h = 3h - \tfrac12\Delta h - 3h = -\tfrac12\Delta h\).
  For the endomorphism \(\mathbb M^a{}_b = -g^{ac}G_{cb}\), with
  \(G(\gamma) = -\gamma\) and \(\delta g^{ac} = -h^{ac}\), this gives
  \(\delta\mathbb M = -h + \tfrac12\Delta h\), which is trace-free. At
  \(\mathbb M = \mathrm{Id}\) this gives
  \(\delta\tilde K = h - \tfrac12\Delta h\) as an endomorphism. Lowering
  the index with \(g = \gamma + h\) adds one more \(h\), so the
  \((0,2)\) variation is \(\delta K = \tfrac12(-\Delta + 4)h\).
\item
  \emph{The connection.} At the umbilic background the variation of the
  Christoffel symbols inside \(\mathrm{Cod}\) contributes
  \(-\mathrm{Cod}\,h\): since \(\mathrm{Cod}_g\,g = 0\) for every \(g\),
  the variation of \(\mathrm{Cod}_g\) applied to \(\tilde K_0 = \gamma\)
  is \(-\mathrm{Cod}\,h\).
\end{itemize}

So
\(DF_\gamma h = \mathrm{Cod}\,\tfrac12(-\Delta + 4)h - \mathrm{Cod}\,h = \mathrm{Cod}\,\tfrac12(-\Delta + 2)h\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{2}
\item
  Applying \(\nabla^a\) to \(\nabla_ah_{bc} = \nabla_bh_{ac}\) and using
  the commutator gives \(\Delta h = 3h\). But \(-\Delta \geq 0\) on TT,
  and \(S^3\) is closed. The argument is global: locally there are
  nonzero trace-free Codazzi tensors, for instance
  \(\nabla^2f + f\gamma\) with \(f = \cos 2r/\sin r\) on the punctured
  sphere (\texttt{test\_354} P6).
\item
  Expanding,
  \(\lVert\mathrm{Cod}\,h\rVert^2 = 2\lVert\nabla h\rVert^2 - 2\int\nabla_ah_{bc}\nabla^bh^{ac}\).
  Integrate by parts and use \(\nabla^a\nabla_bh_{ac} = 3h_{bc}\) to get
  \(\int\nabla_ah_{bc}\nabla^bh^{ac} = -3\lVert h\rVert^2\). On TT, (2)
  and this give
  \[\lVert DF_\gamma h\rVert^2 = 2\lVert\nabla k\rVert^2 + 6\lVert k\rVert^2 = 2\langle k, (-\Delta + 3)k\rangle, \qquad k = \tfrac12(-\Delta + 2)h,\]
  and \(-\Delta\) commutes with itself.
\item
  TT is not a subbundle, so the semi-Fredholm theorem for operators with
  injective symbol does not apply as it stands. Two standard repairs
  close it.
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \emph{Augment.}
  \(\mathcal A = (\mathrm{Cod}, \mathrm{div}, d\circ\mathrm{tr})\) is a
  first-order operator on the full symmetric bundle with injective
  symbol: the trace symbol removes \(\mathrm{tr}\,H\), the divergence
  symbol removes \(\xi^aH_{ab}\), and on what is left
  \(\lVert\xi\wedge H\rVert^2 = 2\lvert\xi\rvert^2\lVert H\rVert^2\).
  Its kernel is \(\mathbb R\gamma\), by (3). The elliptic estimate for
  \(\mathcal A\) and compactness give a lower bound for
  \(\mathrm{Cod} : C^{k-2,\alpha}_{TT} \to C^{k-3,\alpha}\). Since the
  rough Laplacian preserves TT and \(-\Delta + 2 \geq 8\) there,
  \(\tfrac12(-\Delta + 2) : C^{k,\alpha}_{TT} \to C^{k-2,\alpha}_{TT}\)
  is an isomorphism, and (2) gives the lower bound for
  \(DF_\gamma\vert_{TT}\).
\item
  \emph{Project.} \(\Pi_{TT}\) is a pseudodifferential operator of order
  zero, bounded on \(C^{k,\alpha}\) for \(\alpha \in (0,1)\), and
  \((DF_\gamma\vert_{TT})^*DF_\gamma\vert_{TT}\) is elliptic in that
  calculus.
\end{itemize}

Complementation is by
\(P = DF_\gamma\,(\Pi_{TT}DF_\gamma^*DF_\gamma\Pi_{TT})^{-1}\,\Pi_{TT}DF_\gamma^*\),
the inverse taken on TT. By (4),
\(\Pi_{TT}DF_\gamma^*DF_\gamma\Pi_{TT} = \tfrac12(-\Delta + 3)(-\Delta + 2)^2\)
on TT, so the inverse is a function of the rough Laplacian, of order
\(-6\). The factor after \(DF_\gamma\) is then a pseudodifferential
operator of order \(-3\), bounded from \(C^{k-3,\alpha}\) to
\(C^{k,\alpha}_{TT}\), and \(P\) is a bounded projection of
\(C^{k-3,\alpha}\) onto the range. \(\square\)

\emph{Checks.} (1)--(3) and (5) are the content of mathematics paper 1
(Thrussell 2026a), Theorem B. Part (2) is checked as an operator
identity, not only on eigenmodes. On random tensors that are
transverse-traceless to the order that matters at a point, the
linearisation of the full nonlinear operator equals
\(\mathrm{Cod}\circ\tfrac12(-\Delta + 2)\), exactly; a tensor whose
trace has nonzero gradient fails it (\texttt{test\_336} P1). Part (4) is
the audit's (P1-X01). It is checked pointwise at level 3, on the
constant trace-free tensors of a left-invariant frame of
\(S^3 = SU(2)\), where \(\lvert\nabla h\rvert^2 = 6\lvert h\rvert^2\)
and \(\lvert\mathrm{Cod}\,h\rvert^2 = 18\lvert h\rvert^2\)
(\texttt{test\_336} P2). The augmented symbol of (5) is
\texttt{test\_336} P3. The kernel statements of (1) are checked with the
full nonlinear operator, exactly, at a point (\texttt{test\_327}
P1--P2).

\textbf{Remark 6.1 (the multipliers).} The singular values of
\(DF_\gamma\) on TT at level \(n\) are \(n(n^2 - 1)/\sqrt2\). The
numbers \(n(n^2 - 1)\) are the eigenvalues, level by level, of Branson's
third-order conformally covariant operator on functions on \(S^3\),
\(P_3 = \sqrt{-\Delta + 1}\,(-\Delta)\) (Branson 1995; Beckner 1993).
The coincidence is an identity of operators. Let
\(C(g) = \mathrm{Cod}_g\big(\mathrm{Ric} - \tfrac14Rg\big)\) be the
Cotton tensor, the Codazzi tensor of the Schouten tensor in dimension
three. At \(\gamma\), \(\tilde K = \gamma\) and the Schouten tensor is
\(\tfrac12\gamma\), both Codazzi, and varying each along
\(\gamma + \varepsilon H\) gives the same tensor:
\[DF_\gamma(H) = DC_\gamma(H) = \mathrm{Cod}_\gamma\big(\dot{\mathrm{Ric}} - \tfrac14\dot R\,\gamma - 2H\big)\]
pointwise, for every symmetric \(H\). (For \(\tilde K\):
\(\gamma\dot{\mathbb M} = -\dot{\mathrm{Ric}} + \tfrac12\dot R\gamma + 2H\)
and \(\mathrm{tr}\,\dot{\mathbb M} = \tfrac12\dot R\), so
\(\delta\tilde K = \dot{\mathrm{Ric}} - \tfrac14\dot R\gamma - H\); for
the Schouten tensor,
\(\dot P = \dot{\mathrm{Ric}} - \tfrac14\dot R\gamma - \tfrac32H\); and
the variation of \(\mathrm{Cod}\) acting on \(c\gamma\) is
\(-c\,\mathrm{Cod}_\gamma H\).) So \(DF_\gamma\) is the linearised
Cotton operator. The Cotton tensor is conformally invariant in dimension
three, so its linearisation at the conformally flat \(\gamma\) commutes
with the conformal group \(SO(4,1)\), and it vanishes on the conformal
and Lie directions on every open subset of \(S^3\), since \(C = 0\) on
locally conformally flat metrics; the shell dipole of Proposition 6.2(3)
is such a local direction. (\texttt{test\_625}: the identity exactly at
two rational points for a general polynomial \(H\), with the conformal
and Lie controls.)

Dualising the antisymmetric pair,
\({\star} T_{cd} = \tfrac12\epsilon_c{}^{ab}T_{abd}\), turns \(C\) into
the Cotton--York tensor \(Y = {\star} C\), which is symmetric,
trace-free and divergence-free for every metric, with \(Y(\gamma) = 0\).
So \({\star} DF_\gamma = DY_\gamma\) maps all of \(\mathrm{Sym}^2\) into
TT. On TT, \({\star}\mathrm{Cod}\) is the curl,
\((\mathrm{curl}\,h)_{cd} = \epsilon_c{}^{ab}\nabla_ah_{bd}\); it
satisfies \(\mathrm{curl}^2 = \nabla^*\nabla + 3\) there, and at level
\(n\) its eigenvalues are \(+n\) and \(-n\), one on each chiral summand,
each of dimension \(n^2 - 4\). Hence
\[2{\star} DF_\gamma\vert_{TT} = \mathrm{curl}\circ(-\Delta + 2) \quad\text{has eigenvalues}\quad \pm\,n(n^2 - 1),\]
Branson's multipliers exactly; the \(1/\sqrt2\) of the singular values
is \(\lvert C\rvert^2 = 2\lvert{\star} C\rvert^2\). The covariance is
explicit. For a conformal map \(\Phi\) of \(S^3\) with
\(\Phi^*\gamma = \Omega^2\gamma\), naturality and
\(C(\Omega^2g) = C(g)\) give
\(DC_\gamma(\Omega^{-2}\Phi^*H) = \Phi^*DC_\gamma(H)\), and since
\(\epsilon_c{}^{ab}\) scales by \(\Omega^{-1}\),
\[DY_\gamma(\Omega^{-2}\Phi^*H) = \Omega\,\Phi^*DY_\gamma(H),\] with
conformal weights \(0\) and \(3\): \(2{\star} DF_\gamma\) is Branson's
third-order intertwiner on trace-free tensors (Branson 1995). With
Theorem E(1)--(3) it closes the exact sequence
\[0 \to \mathfrak{so}(4,1) \to \mathfrak X(S^3) \xrightarrow{\;\mathcal K\;} \mathrm{Sym}^2_0 \xrightarrow{\;2{\star} DF_\gamma\;} TT \to 0,\]
exact at \(\mathrm{Sym}^2_0\) by Theorem E and onto TT because
\(2{\star} DF_\gamma\) is invertible there. (\texttt{test\_629}: the
curl spectrum and \(\mathrm{curl}^2 = \nabla^*\nabla + 3\) on TT for
levels up to 7, by the Peter--Weyl decomposition of \(SU(2)\); the
covariance exactly for a Möbius dilation.)

The \(\zeta\)-function \(\sum_{n \geq 3}2(n^2 - 4)\lambda_n^{-s}\)
continues to \(s = 0\) with the value
\[2\big[\zeta_H(-2,3) - 4\zeta_H(0,3)\big] = 10\] for
\(\lambda_n = n(n^2 - 1)\), for \(\lambda_n = \tfrac12n^2(n^2 - 1)^2\),
and indeed for any
\(\lambda_n = c\,n^p(1 + a_1n^{-2} + a_2n^{-4} + \cdots)\), a convergent
expansion in even powers of \(1/n\). The binomial terms of the
continuation would need a pole at \(2k - 2 = 1\) or \(2k = 1\), and
there is none. Odd powers do contribute: \(\lambda_n = n^3(1 + a/n)\)
gives \(\zeta(0) = 10 + 8a/3 - 2a^3/9\) (\texttt{test\_333}; the two
multipliers above are \texttt{test\_336} P4). Ten is the dimension of
the conformal algebra \(\mathfrak{so}(4,1)\) of \(S^3\).

\emph{Why ten.} The count is a theorem. On a closed manifold of odd
dimension the heat expansion of a Laplace-type operator \(L\) has no
\(t^0\) term (Gilkey 1995), so \(\zeta_L(0) = -\dim\ker L\); shifting
\(L\) by a constant changes nothing, since \(\zeta_L\) has poles only at
half-integers. So the regularised count of all the modes of such an
operator is zero, and removing finitely many modes subtracts their
number. On \(S^3\) the trace-free tensors split \(L^2\)-orthogonally as
\(\mathrm{TT} \oplus \mathrm{im}\,\mathcal K\), where
\(\mathcal K\xi = \mathcal L_\xi\gamma - \tfrac23(\mathrm{div}\,\xi)\gamma\)
is the conformal Killing operator, injective on the complement of the
ten conformal Killing fields. On an Einstein manifold the Lichnerowicz
Laplacian intertwines the Lie derivative,
\(\Delta_L\mathcal L_\xi\gamma = \mathcal L_{\Delta_H\xi}\gamma\) with
\(\Delta_H\) the Hodge Laplacian on 1-forms, and commutes with the trace
and with multiplication by \(\gamma\) (Lichnerowicz 1961; Besse 1987,
Chapter 1). On trace-free tensors on the unit \(S^3\),
\(\Delta_L = \nabla^*\nabla + 6\). Hence
\[(-\Delta + 2)\,\mathcal K = \mathcal K\,(\Delta_H - 4).\] So
\(-\Delta + 2\) preserves \(\mathrm{im}\,\mathcal K\), and, being
self-adjoint, preserves TT too. On \(\mathrm{im}\,\mathcal K\) it is
\(\Delta_H - 4\) on 1-forms with the conformal Killing fields removed.
Both are Laplace-type, so the trace-free tensors count 0,
\(\mathrm{im}\,\mathcal K\) counts \(0 - 10\), and TT counts
\(0 - (-10) = 10\) for the eigenvalues \(n^2 - 1\) of \(-\Delta + 2\) on
TT. By the continuation above, the same 10 holds for every \(\lambda_n\)
in the even-power class, the multipliers \(n(n^2 - 1)\) among them. The
spectra confirm it sector by sector. The exact part of
\(\mathrm{im}\,\mathcal K\) is \(\mathcal K(\nabla f) = 2\nabla^2_0f\),
with \(f\) at levels \(n \geq 3\), multiplicity \(n^2\), eigenvalue
\(n^2 - 5\): it counts \(\zeta(-2) - 1 - 4 = -5\). The coexact part has
levels \(m \geq 3\), multiplicity \(2(m^2 - 1)\), eigenvalue
\(m^2 - 4\): it counts \(-5\), the six Killing fields removed
(\texttt{test\_627}).

Over all \(n \geq 1\) the TT multiplicity counts 4, and the \(n = 1\)
term \(2(1 - 4) = -6\) makes up the difference. The scalar count is the
same theorem for Obata's operator, the trace-free Hessian
\(f \mapsto \nabla^2_0f\), whose kernel is the constants and the first
harmonics (Obata 1962): the scalar levels \(n \geq 3\) count
\(0 - 1 - 4 = -5\). The determinant is
\(\ln\det_\zeta\big(n(n^2 - 1)\big)\vert_{TT} = -14.0371968\ldots\),
computed by differentiating the continuation and, independently, from a
closed form in Hurwitz zeta values (\texttt{test\_336} P4).

\textbf{Proposition 6.2 (conformal directions modulo Lie, and the
detector).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Translating the unit sphere by \(\varepsilon e\) gives, as a
  radial graph,
  \(u = \varepsilon\langle e, \hat n\rangle + O(\varepsilon^2)\), a
  first harmonic. So the four ambient translations are conformal
  directions that lie in the Lie orbit, and they make the sum in Theorem
  E(1) non-direct.}
\item
  \emph{On conformal directions,
  \(\delta R(2u\gamma) = -4(\Delta + 3)u\). Because \(R(\gamma)\) is
  constant, \(\delta R\) vanishes on the Lie orbit. For
  \(u \in C^\infty(S^3)\), \(2u\gamma\) lies in the Lie orbit iff \(u\)
  lies in the span of the first harmonics iff
  \(\delta R(2u\gamma) = 0\). So \(\delta R\) detects conformal
  directions modulo the Lie orbit.}
\item
  \emph{(The shell dipole is local.) In hyperspherical coordinates
  \(\gamma = dr^2 + \sin^2r\,\hat\gamma\), on the punctured region
  \(0 < r < \pi\), the tensor \(h = 2\lambda\cos\theta\,dr^2\) equals
  \(2w\gamma + \mathcal L_\eta\gamma\) with}
  \[w = (\lambda + c\sin r)\cos\theta,\] \emph{for any constant \(c\).
  The \(c\sin r\) member is a translation. On the \(\lambda\) member,}
  \[\delta R = 4\lambda(2\cot^2r - 1)\cos\theta,\] \emph{which grows
  like \(8\lambda\cos\theta/r^2\) at the poles. So \(h\) is a local
  deformation on punctured shells, annihilated by \(DF_\gamma\) there
  and not in the Lie orbit. It does not extend to a smooth tensor on
  \(S^3\).}
\end{enumerate}

\emph{Proof.} (1)
\(\lvert\hat n + \varepsilon e\rvert = 1 + \varepsilon\langle e, \hat n\rangle + O(\varepsilon^2)\),
and \(\langle e, \hat n\rangle\) is a first harmonic.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  For \(h = 2u\gamma\),
  \(\delta R = -\Delta\,\mathrm{tr}\,h + \nabla^a\nabla^bh_{ab} - h^{ab}R_{ab} = -6\Delta u + 2\Delta u - 12u\).
  Invariance: \(\delta_XR = \mathcal L_XR = 0\). The equivalence follows
  from the proof of Theorem E(1).
\item
  Write the axisymmetric \(\ell = 1\) generator as the 1-form
  \(\eta = q(r)\cos\theta\,dr + k(r)\sin\theta\,d\theta\), with
  \(w = s(r)\cos\theta\), and match components of
  \(h = 2w\gamma + \mathcal L_\eta\gamma\), where
  \((\mathcal L_\eta\gamma)_{ab} = \nabla_a\eta_b + \nabla_b\eta_a\).
  The \(rr\) component gives \(q' = \lambda - s\). The \(\theta\theta\)
  component, with which the \(\varphi\varphi\) one agrees, gives
  \(k = -s\sin^2r - q\sin r\cos r\). Substituting both into the
  \(r\theta\) component, \(k' - q - 2k\cot r = 0\), the \(q\) terms
  cancel, leaving \(-s'\sin r + (s - \lambda)\cos r = 0\). Finally
  \(-\Delta\cos\theta = 2\cos\theta/\sin^2r\). \(\square\)
\end{enumerate}

So the \(\ell = 1\) kernel is not a direct sum of translations, moduli
and Lie directions: the three overlap, and the shell dipoles are local.
Theorem E's global kernel is unaffected. Parts (2) and (3) are checked
with the full nonlinear operator, exactly, at a point: the detector, its
vanishing on a first harmonic, and, on the dipole,
\(\delta R = 4\lambda(2\cot^2r - 1)\cos\theta = 5\lambda/26\) at the
test point \(\cos r = 3/5\), \(\cos\theta = 5/13\) (\texttt{test\_327}
P4). The decomposition in (3) is checked symbolically, for every \(c\),
with \(\eta_r = (c\cos r + q_0)\cos\theta\) and
\(\eta_\theta = -(c\sin r + q_0\sin r\cos r + \lambda\sin^2r)\sin\theta\)
(\texttt{test\_336} P5).

\textbf{Proposition 6.3 (a kernel direction, two paths).} \emph{Let
\(f = x_0x_1\vert_{S^3}\), a harmonic at level \(n = 3\). The paths}
\[g_{\rm conf}(t) = e^{2tf}\gamma, \qquad g_{\rm rad}(t) = e^{2tf}\big(\gamma + t^2\,df\otimes df\big)\]
\emph{have the same first variation \(2f\gamma \in \ker DF_\gamma\). The
second is the metric of the embedding \(x_t(p) = e^{tf(p)}p\), so
\(F(g_{\rm rad}(t)) = 0\) for every \(t\) small enough that
\(g_{\rm rad}(t) \in \mathcal U\). For the first,}
\[F(g_{\rm conf}(t)) = -t^2\,DF_\gamma(df\otimes df) + O(t^3), \qquad DF_\gamma(df\otimes df) \neq 0.\]
\emph{So the straight path along a kernel direction leaves the zero set
at second order. The kernel is tangent to the realizable set, here along
the radial lift, but the straight line is not.}

\emph{Proof.} \(\lvert d(e^{tf}p)\rvert^2 = e^{2tf}(\gamma + t^2df^2)\)
because \(p\cdot dp = 0\). Then
\(g_{\rm conf} = g_{\rm rad} - t^2e^{2tf}df\otimes df\), and Taylor's
theorem about \(g_{\rm rad}(t)\) gives the expansion. That
\(DF_\gamma(df\otimes df) \neq 0\) is an exact computation at one point
(\texttt{test\_327} P3). There the whole expansion is also checked with
the full nonlinear operator: the \(t^0\) and \(t^1\) terms vanish, the
\(t^2\) term is \(-DF_\gamma(df\otimes df)\), and the radial lift gives
zero through \(t^2\). \(\square\)

The expansion is the audit's (XP02). The companion paper gives a global
form of the same fact: along \(g_{\rm conf}\) the total absolute
curvature has the deficit \(J = 2\pi^2 - \pi^2t^4/12 + O(t^6)\), which
certifies non-realizability for small \(t \neq 0\).

\textbf{Remark 6.4 (local structure near \(\gamma\)).} Theorem E(5) is
the input an implicit-function argument needs: modulo the diffeomorphism
action, the realizable set near \(\gamma\) should be a manifold modelled
on the conformal directions. We do not carry this out. On the convex
branch the companion paper describes the realizable set globally and at
finite amplitude: the radial graphs, up to rigid motion. The equivariant
construction is listed in §13.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{a-worked-non-round-family-shells}{%
\subsection{7. A worked non-round family:
shells}\label{a-worked-non-round-family-shells}}

This section treats metrics foliated by round 2-spheres. There \(F\) can
be computed in closed form, and the realizable members can be written
down. Everything is local on the region where the shells are
nondegenerate, \(\Phi > 0\).

\hypertarget{shell-metrics-and-their-realization}{%
\subsubsection{7.1 Shell metrics and their
realization}\label{shell-metrics-and-their-realization}}

A \textbf{shell metric} is
\[g_0 = A(r)^2dr^2 + \Phi(r)^2\hat\gamma, \qquad \hat\gamma\ \text{the unit round metric on } S^2,\]
with \(A, \Phi > 0\). Two sectional curvatures control it:
\[Q = \frac{A^2 - \Phi'^2}{A^2\Phi^2}\ \ (\text{tangential}), \qquad P = \frac{A'\Phi' - A\Phi''}{A^3\Phi}\ \ (\text{radial}),\]
and in the orthonormal frame \(\mathbb M_0 = \mathrm{diag}(Q, P, P)\).
We work on the \textbf{positive branch} \(Q, P > 0\). There \(g_0\) is
realized by the hypersurface of revolution
\(x = (\Phi(r)\hat n, Z(r)) \subset \mathbb R^3\times\mathbb R\) with
\(Z' = \sqrt{A^2 - \Phi'^2}\). Its principal curvatures are
\[\kappa_{\rm sph} = \sqrt Q\ \text{(twice)}, \qquad \kappa_{\rm mer} = P/\sqrt Q,\]
so \(\tilde K_0 = \mathrm{diag}(P/\sqrt Q, \sqrt Q, \sqrt Q)\), and
\(T_1\) is positive definite: the TT slice serves along the family. On
the round base, \(A = 1\) and \(\Phi = \sin r\), we have \(Q = P = 1\).

\hypertarget{first-order-the-radial-coefficient-family}{%
\subsubsection{7.2 First order: the radial-coefficient
family}\label{first-order-the-radial-coefficient-family}}

Deform the radial coefficient by a shell harmonic:
\[A \longmapsto A(1 + \varepsilon Y), \qquad -\hat\Delta Y = \Lambda Y,\ \ \Lambda = \ell(\ell + 1),\]
that is, \(h = 2A^2Y\,dr^2\). For \(\ell \geq 1\) the harmonic \(Y\) is
singular where the shells degenerate, so the statement is local on
\(\{\Phi > 0\}\).

\textbf{Theorem F (the shell classification).} \emph{On every base of
the positive branch, the linearised residual \(C = DF_{g_0}(h)\) has
exactly the components}
\[C_{rar} = -\frac{\Lambda - 2}2\cdot\frac{A^3}{\Phi\sqrt{A^2 - \Phi'^2}}\,\partial_aY, \qquad
C_{abc} = -\frac{\Lambda - 2}2\cdot\frac{\sqrt{A^2 - \Phi'^2}}{A\Phi P}\big(\hat\gamma_{bc}\partial_aY - \hat\gamma_{ac}\partial_bY\big),\]
\[C_{rab} = \mathfrak D(r)\,T_{ab}[Y], \qquad T_{ab}[Y] = \big(\hat\nabla_a\hat\nabla_b - \tfrac12\hat\gamma_{ab}\hat\Delta\big)Y,\]
\emph{with \(a, b, c\) angular, all other components zero, and}
\[\mathfrak D = -\partial_r\Big(\frac{\sqrt Q}P\Big) + \frac{\Phi'}\Phi\cdot\frac{\sqrt Q}P - \frac{A\Phi'}{\sqrt{A^2 - \Phi'^2}},\]
\emph{a function of \(r\) alone that vanishes identically on the round
base. Consequently:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Kernel.) \(C = 0\) iff \(\ell \in \{0, 1\}\). At \(\ell = 0\)
  all three families vanish because \(\partial_aY = 0\) and
  \(T[\mathrm{const}] = 0\). At \(\ell = 1\) the first two vanish
  because \(\Lambda = 2\), and the third by Obata's identity on \(S^2\),
  \(T[Y_1] = 0\).}
\item
  \emph{(Exclusion, for this family.) For \(\ell \geq 2\) the first
  family alone is nonzero wherever \(\partial_aY \neq 0\), since its
  prefactor is positive on the branch. So no deformation \textbf{of this
  family} with \(\ell \geq 2\) is realizable at first order, on any
  base. Shapes outside the family are not barred: radial graphs are
  realizable for every \(\ell\) (Theorem E(1)).}
\end{enumerate}

\emph{Proof.} Write the lapse of the \(r\)-foliation as
\(\mathcal N = A(1 + \varepsilon Y)\). The shell metric
\(\Phi^2\hat\gamma\) is unchanged, and the shells are umbilic with
\(\kappa_{ij} = \tilde\theta q_{ij}\),
\(\tilde\theta = \Phi'/(\mathcal N\Phi)\). Three identities of the
foliation give the five components of \(\mathbb M_1 = \delta\mathbb M\):

\begin{itemize}
\tightlist
\item
  the Gauss (Hamiltonian) identity gives
  \(\mathbb M_1{}^r{}_r = 2Y\Phi'^2/(A^2\Phi^2)\);
\item
  the momentum identity gives
  \(\mathbb M_1{}^r{}_\theta = -\Phi'\partial_\theta Y/(A^2\Phi)\) and
  \(\mathbb M_1{}^\theta{}_r = -\Phi'\partial_\theta Y/\Phi^3\);
\item
  the radial Riccati identity gives
  \(\mathbb M_1{}^\theta{}_\theta = -\cot\theta\,\partial_\theta Y/\Phi^2 - 2YP\)
  and
  \(\mathbb M_1{}^\varphi{}_\varphi = -\partial_\theta^2Y/\Phi^2 - 2YP\)
  (axisymmetric \(Y\); the general case is the same with covariant
  derivatives). The \(\theta\theta\) and \(\varphi\varphi\) entries
  carry each other's Hessian components because \(\mathbb M\) acts on
  the shell block as a \(2\times2\) adjugate.
\end{itemize}

These are coordinate components. Lowered with \(g_0\), \(\mathbb M_1\)
is symmetric, with
\((\mathbb M_1)_{r\theta} = -\Phi'\partial_\theta Y/\Phi\)
(\texttt{test\_344} P2).

Differentiating \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\)
gives, for the endomorphism,
\[\delta\tilde K = \sqrt{\det\mathbb M_0}\,\big[S\,\mathbb M_0^{-1} - \mathbb M_0^{-1}\mathbb M_1\mathbb M_0^{-1}\big], \qquad
S = \tfrac12\mathrm{tr}(\mathbb M_0^{-1}\mathbb M_1) = \frac{Y\Phi'^2}{A^2 - \Phi'^2} + \frac{\Lambda Y}{2\Phi^2P} - 2Y.\]
Lower the index:
\(\tilde h_{ab} = \delta(\tilde K_{ab}) = g_{0,ac}\,\delta\tilde K^c{}_b + h_{ac}\tilde K_0{}^c{}_b\),
whose metric term is \(h_{rr}\tilde K_0{}^r{}_r = 2A^2YP/\sqrt Q\) in
the \(rr\) slot. Then add the connection's variation. The Codazzi tensor
has three \(SO(3)\)-covariant parts:

\begin{itemize}
\tightlist
\item
  The \((r, a, r)\) part collapses through the factorisations
  \(A^3\Phi'' - A^2A'\Phi' - A\Phi'^2\Phi'' + A'\Phi'^3 = -QPA^5\Phi^3\)
  and \((A'\Phi' - A\Phi'')\sqrt{A^2 - \Phi'^2} = PA^4\Phi^2\sqrt Q\).
\item
  In the \((a, b, c)\) part the trace term \(S\) cancels. The factor
  \(\Lambda - 2\) comes from the term \(\Lambda Y/(2\Phi^2P)\) of \(S\)
  against \(-2Y\).
\item
  The \((r, a, b)\) part sees only the trace-free part of \(\tilde h\)
  on the shell, which is \(-(\sqrt Q/P)\,T_{ab}[Y]\), and its \((r, a)\)
  part \(A\Phi'\partial_aY/\sqrt{A^2 - \Phi'^2}\). The contractions with
  \(\Gamma^c{}_{ra} = (\Phi'/\Phi)\delta^c{}_a\) give the three terms of
  \(\mathfrak D\). The trace parts, including the term in
  \(\Gamma^r{}_{ab}\tilde h_{rr}\) with
  \(\Gamma^r{}_{ab} = -(\Phi\Phi'/A^2)\hat\gamma_{ab}\), cancel.
\end{itemize}

Reflection \(\varphi \mapsto -\varphi\) kills every component with an
odd number of \(\varphi\) indices, so the list is complete. \(\square\)

\emph{Three derivations and their checks.} Mathematics paper 1
(Thrussell 2026a) derives Theorem F three ways, with disjoint inputs:

\begin{itemize}
\tightlist
\item
  the foliation identities above;
\item
  direct linearisation of
  \(g \mapsto \mathbb M \mapsto \tilde K \mapsto \mathrm{Cod}\);
\item
  explicit embeddings.
\end{itemize}

All three families are reproduced from the full nonlinear chain, in
exact jets, on six base--radius configurations: the round base, three
non-round bases (one at two radii) and a constant-ratio base. This is
done at \(\ell = 0, 1, 2, 3\) and at two angular points, together with
the vanishing of the other five components and the kernel at
\(\ell \in \{0, 1\}\) (\texttt{test\_337} P1--P6). The independent audit
had rebuilt the chain on a further base, \(A = 1 + r^2\),
\(\Phi = r + r^3/10\), at \(\ell = 1, 2, 3\) (P1-X02). The identity
\(\lVert T[Y_\ell]\rVert^2 = \tfrac12\Lambda(\Lambda - 2)\lVert Y_\ell\rVert^2\)
(Bochner) shows that the third family vanishes exactly at
\(\ell \in \{0, 1\}\), by two mechanisms: the gradient at \(\ell = 0\),
and Obata at \(\ell = 1\).

\textbf{Proposition 7.1 (the prefactor is a curvature invariant).}
\emph{On the positive branch,}
\[\mathfrak D = \frac{1}{\kappa_{\rm mer}}\,\partial_r\ln\frac{\kappa_{\rm mer}}{\kappa_{\rm sph}}.\]
\emph{So \(\mathfrak D(r_0) = 0\) iff the ratio of principal curvatures
is stationary at \(r_0\). And \(\mathfrak D \equiv 0\) iff that ratio is
a constant \(c\), which is the two-parameter family
\(\Phi'^2 = A^2(1 - C_0^2\Phi^{2c})\), with the round base at
\(C_0 = c = 1\).}

\emph{Proof.} \(\sqrt Q/P = 1/\kappa_{\rm mer}\). The Codazzi equation
of the base,
\(\kappa_{\rm sph}' = (\Phi'/\Phi)(\kappa_{\rm mer} - \kappa_{\rm sph})\),
collapses the three terms. \(\square\)

This is checked symbolically on a general base and on the constant-ratio
family, and against the full nonlinear chain on five bases, two of them
(the round one and \(A = 2\), \(\Phi = 2r - r^2\)) with
\(\mathfrak D \equiv 0\) (\texttt{test\_337} P4, P8, P9).

\textbf{Remark 7.2 (a quantitative form).} Write
\(Z' = \sqrt{A^2 - \Phi'^2}\), and let
\(\lvert C\rvert^2 = C_{ijk}C^{ijk}\) be the full contraction. The first
family alone gives, on an interior shell,
\[\int_{S^2_r}\lvert C\rvert^2\,dA \;\geq\; \frac{\Lambda(\Lambda - 2)^2}2\cdot\frac{A^2}{\Phi^2Z'^2}\int_{S^2}Y_\ell^2\,d\Omega\]
(the audit's P1-X05). The two index orders \(C_{rar}\) and
\(C_{arr} = -C_{rar}\) each contribute half. This is a bound on the
linearised residual, not an exclusion at finite amplitude.

\hypertarget{hypersurfaces-swept-by-round-spheres}{%
\subsubsection{7.3 Hypersurfaces swept by round
spheres}\label{hypersurfaces-swept-by-round-spheres}}

The \(\ell = 1\) kernel of Theorem F is populated by actual
hypersurfaces, and in two ways.

Let \(x(r, \omega) = x_0(r) + \Phi(r)R(r)(\omega, 0)\), with
\(x_0(r) \in \mathbb R^4\), \(R(r) \in SO(4)\) and \(\omega \in S^2\): a
one-parameter family of round 2-spheres in \(E^4\). Write
\[R^{\mathsf T}x_0' = (a, \alpha) \in \mathbb R^3\times\mathbb R, \qquad R^{\mathsf T}R' = \begin{pmatrix}\rho\times & -b\\ b^{\mathsf T} & 0\end{pmatrix}.\]
So \(a\) is the in-plane velocity of the centre and \(\alpha\) its
velocity out of the shell's 3-plane, \(\rho\) is a rotation within the
3-plane, and \(b\) tilts the 3-plane toward its normal. Label points of
each shell by a Möbius chart \(z = p + iq\) with
\[E = \frac{\lvert z - (u_1 + iu_2)\rvert^2 + u_3^2}{2u_3}, \qquad \hat n = \Big(\frac{p - u_1}E, \frac{q - u_2}E, 1 - \frac{u_3}E\Big),\]
for functions \(u_1, u_2, u_3 > 0\) of \(r\), and write
\(\vec W = (u_1', u_2', u_3')/u_3\).

\textbf{Lemma 7.3 (the chart flow).} \emph{\(E'/E = -\vec W\cdot\hat n\)
exactly. So the chart flow is a conformal Killing field of \(S^2\) with
no \(\ell = 0\) part and no multipole above \(\ell = 1\).}

\emph{Proof.} Differentiate \(E\), and use \((p - u_1)/E = n_1\),
\((q - u_2)/E = n_2\), \(u_3/E = 1 - n_3\). \(\square\)

\textbf{Proposition 7.4 (swept spheres).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{In coordinates \((r, p, q)\) that follow the orthogonal
  trajectories of the shells, the induced metric is}
  \[g = \big[H^2 + (\alpha + \Phi\,b\cdot\hat n)^2\big]dr^2 + \frac{\Phi^2}{E^2}\big(dp^2 + dq^2\big), \qquad H = \Phi' + \Phi\,\vec W\cdot\hat n,\]
  \emph{with \(a = \Phi\vec W\), the chart's rotation absorbed by
  \(\rho\).}
\item
  \emph{Conversely, every metric of this form, for any functions
  \(\Phi > 0\), \(\alpha\), \(b\) and chart data \((u_1, u_2, u_3)\),
  with positive radial coefficient, is induced by such a family. The
  family is obtained by integrating \(R' = R\Omega\) and
  \(x_0' = R(\Phi\vec W, \alpha)\), where \(\Omega\) is built from \(b\)
  and the chart's rotation \(\rho = (u_2', -u_1', 0)/u_3\).}
\end{enumerate}

\emph{Proof.} \(R^{\mathsf T}\partial_rx\) has three parts:

\begin{itemize}
\tightlist
\item
  along \(\hat n\): \(\Phi' + a\cdot\hat n\);
\item
  along the 3-plane's normal: \(\alpha + \Phi\,b\cdot\hat n\);
\item
  tangential: \(a - (a\cdot\hat n)\hat n + \Phi\rho\times\hat n\).
\end{itemize}

The orthogonal-trajectory chart moves \(\hat n\) by minus the tangential
part, divided by \(\Phi\). That is a conformal Killing field (a gradient
of a first harmonic plus a rotation), so the chart is Möbius at each
\(r\). The shells are umbilic in the hypersurface. With respect to the
unit normal \(m\) of a shell within the hypersurface, its second
fundamental form is \(-(\hat n\cdot m)\,g_S/\Phi\), a multiple of the
shell's induced metric \(g_S\) (here \(\hat n\) stands for
\(R(\hat n, 0)\)). So the conformal class of \(dp^2 + dq^2\) is
preserved along the trajectories, and
\((\ln E^{-2})' = 2(a/\Phi)\cdot\hat n\).

\begin{itemize}
\tightlist
\item
  By Lemma 7.3, \(a = \Phi\vec W\).
\item
  The radial coefficient is the squared length of the normal part of
  \(\partial_rx\).
\item
  For (2), choose \(x_0\) and \(R\) so that the three parts match the
  data, and run the computation backwards. The chart flow is
  \(\partial_r\hat n\vert_{p,q} = -\vec W + (\vec W\cdot\hat n)\hat n - \rho\times\hat n\)
  with \(\rho = (u_2', -u_1', 0)/u_3\), so that is the rotation for
  which the \(r\)-lines are orthogonal trajectories (\texttt{test\_344}
  P1). \(\square\)
\end{itemize}

\emph{Checks.} An explicit embedding, built by integrating these
equations with \(\alpha\) and \(b\) chosen independently of the drift,
reproduces the metric to \(10^{-10}\) (\texttt{test\_338} P1). A member
is an immersion wherever its radial coefficient is positive, but need
not lie in \(\mathcal U\): the flat members of Corollary 7.5(1) have
\(\mathbb M \equiv 0\). The polynomial forms \(\mathcal T\) and
\(\mathcal R\) of §8 vanish on every member (Proposition 8.1(4)), and
\(F = 0\) wherever \(\det\mathbb M > 0\). This is checked exactly, in
polynomial form, on a general member with \(\det\mathbb M > 0\)
(\texttt{test\_338} P3).

\textbf{Corollary 7.5 (two subfamilies, and the first-order picture).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Drift.) With \(b = 0\) and \(\alpha = 0\) every shell stays in
  one 3-plane, so the hypersurface is a piece of that 3-plane and}
  \(H^2dr^2 + \Phi^2E^{-2}(dp^2 + dq^2)\) \emph{is Euclidean 3-space in
  non-concentric spherical coordinates. With \(\alpha = s\Phi'\) and
  \(b = s\vec W\), \(s^2 = k/(1 - k)\) and \(0 \leq k < 1\), it is}
  \[\frac{H^2}{1 - k}\,dr^2 + \frac{\Phi^2}{E^2}\big(dp^2 + dq^2\big),\]
  \emph{Szekeres's quasi-spherical metric (Szekeres 1975). Its embedding
  by shift, rotation and tilt is Buckley and Schlegel's (2020, §VIII);
  see also Hellaby and Buckley (2020).}
\item
  \emph{(Tilt.) With no drift, \(\vec W = 0\), the metric
  \([\Phi'^2 + (\alpha + \Phi\,b\cdot\hat n)^2]dr^2 + \Phi^2\hat\gamma\)
  is realizable for any \(\alpha\) and \(b\). If
  \(\alpha \not\equiv 0\), its radial coefficient has the \(\ell = 1\)
  part \(2\alpha\Phi\,b\cdot\hat n\) at first order in \(b\). On the
  positive branch \(\alpha \neq 0\) automatically, since there
  \(A_0^2 = \Phi'^2 + \alpha^2 > \Phi'^2\) (§7.1).}
\item
  \emph{(First order.) About the shell metric with
  \(A_0^2 = \Phi'^2 + \alpha^2\),}
  \[\frac{\delta A}{A_0} = \frac{\Phi\,(\Phi'\vec W + \alpha\,b)\cdot\hat n}{A_0^2},\]
  \emph{which is regular where \(\Phi' = 0\). The tilt changes nothing
  else. Its first-order variation is the \(\ell = 1\) change of the
  radial coefficient with amplitude \(\Phi\alpha b/A_0^2\): Theorem F's
  direction when \(b\) makes that amplitude constant, and in the
  first-order kernel for every \(b\). The drift also shears the shell
  labels. In shell coordinates, with fixed labels on each shell, its
  variation is that direction plus an off-diagonal \(\ell = 1\) term
  \(\varepsilon\beta\sin\theta\,(dr\,d\theta + d\theta\,dr)\), which is
  itself in the first-order kernel. On the round base, for the radial
  modulation \(2\varepsilon\cos\theta\), \(\beta = -\tan r\).}
\end{enumerate}

\emph{Proof.} (1) is Proposition 7.4 with those choices; flatness is the
case \(k = 0\). (2) and (3) are Proposition 7.4 and a first-order
expansion. For the drift in shell coordinates,
\(x = x_0(r) + \Phi\hat n\) gives
\(g_{rr} = \lvert x_0' + \Phi'\hat n\rvert^2 + \ldots\) and
\(g_{r\theta} = \Phi\,x_0'\cdot\partial_\theta\hat n\). The drift's
variation and the \(\ell = 1\) direction both lie in the first-order
kernel, so their difference, the off-diagonal term, does too.
\(\square\)

The shell-coordinate formulas, with the round-base value of \(\beta\),
are checked symbolically (\texttt{test\_338} P8). The first-order kernel
statements, for an \(r\)-dependent \(\ell = 1\) amplitude and for the
off-diagonal term alone, are checked with the full operator on three
non-round bases (\texttt{test\_337} P7).

Part (2) is checked with the full operator, exactly, on a non-round
base: at two points, with \(\mathbb M\) positive definite, and also for
an axisymmetric tilt (\texttt{test\_338} P2, P5, P6).

\emph{In plain terms.} In three dimensions an \(\ell = 1\) change of the
radial coefficient of nested spheres can only come from translating
their centres, and the translation also shears the labels on the shells.
In \(E^4\) it can come instead from tilting the spheres' 3-planes, and
then nothing else changes. An earlier version asserted that the
\(\ell = 1\) amplitude must equal \(\Phi\,\vec W\cdot\hat n\). Part (2)
refutes this whenever \(\alpha \not\equiv 0\) (Appendix C).

\textbf{Proposition 7.6 (the Lorentz model of a shell; nesting).}
\emph{Put}
\[V = \frac1{2u_3}\big(1,\ -u_1,\ -u_2,\ u_1^2 + u_2^2 + u_3^2\big) \in \mathbb R^4, \qquad \mathcal Q(V) = 4(V_0V_3 - V_1^2 - V_2^2),\]
\emph{a quadratic form of signature \((1,3)\), with polarisation
\(\mathcal B(X, Y) = \tfrac12\big(\mathcal Q(X + Y) - \mathcal Q(X) - \mathcal Q(Y)\big)\),
so that \(\mathcal B(X, X) = \mathcal Q(X)\). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\mathcal Q(V) = 1\);}
\item
  \emph{\(-\mathcal Q(dV) = (du_1^2 + du_2^2 + du_3^2)/u_3^2\), so
  \((u_1, u_2, u_3)\) is \(V\) on the hyperboloid model of \(H^3\) and
  \(\lvert\vec W\rvert = \lvert V'\rvert\);}
\item
  \emph{\(E = \tfrac12\mathcal B(V, N)\), with
  \(N = (1, -p, -q, p^2 + q^2)\) null;}
\item
  \emph{with \(\mathcal Y = \Phi V\),
  \(\mathcal Q(\mathcal Y') = \Phi'^2 - \Phi^2\lvert\vec W\rvert^2\).}
\end{enumerate}

\emph{So \(H > 0\) in every direction iff
\(\Phi' > \Phi\lvert\vec W\rvert\), iff \(r \mapsto \Phi V(r)\) is a
future-directed timelike curve,
\(\mathcal B(\mathcal Y', V) = \Phi' > 0\). For the flat member of
Corollary 7.5(1) this is the condition that the shells are nested round
spheres. In Szekeres's setting it is the no-shell-crossing condition of
Hellaby and Krasiński (2002, their eq. 92), restated as a causal
condition. The Möbius freedom of the chart is \(SO^+(1,3)\) acting on
\(V\).}

\emph{Proof.} (1)--(4) are direct computation, and the last statement is
Lemma 7.3 with \(\min_{\hat n}\vec W\cdot\hat n = -\lvert\vec W\rvert\).
\(\square\)

Items (1)--(4) are checked symbolically in \texttt{test\_330} P6, and
Lemma 7.3 in \texttt{test\_330} P5. Each shell is intrinsically round,
with Gauss curvature \(1/\Phi^2\) for every chart (\texttt{test\_338}
P7).

\hypertarget{second-order-at-ell-1}{%
\subsubsection{\texorpdfstring{7.4 Second order at
\(\ell = 1\)}{7.4 Second order at \textbackslash ell = 1}}\label{second-order-at-ell-1}}

The \(\ell = 1\) direction of Theorem F is a first-order kernel, not a
symmetry.

\textbf{Theorem G (second order, round base).} \emph{On the round base,
on interior shells \(0 < r < \pi\), hold the deformation
\(A \mapsto 1 + \varepsilon\cos\theta\) pure to second order. Then the
residual first appears at \(O(\varepsilon^2)\):}
\[C^{(2)}_{r\theta r} = -\frac{2\sin\theta\cos\theta\cos^2r}{\sin^4r}, \quad C^{(2)}_{r\theta\theta} = -\frac{\sin^2\theta\cos r}{\sin^3r}, \quad
C^{(2)}_{r\varphi\varphi} = \frac{\sin^4\theta\cos r}{\sin^3r}, \quad C^{(2)}_{\theta\varphi\varphi} = -\frac{2\sin^3\theta\cos\theta}{\tan^2r}.\]
\emph{Its angular content is pure \(\ell = 2\). The mechanism is
\((\ell{=}1)\times(\ell{=}1) \to \ell{=}0 \oplus \ell{=}2\), with the
\(\ell = 0\) part killed by the gradient prefactor. The obstruction is
removed in two ways:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Tilt.) A second-order correction
  \(\delta A/A = \varepsilon\cos\theta + \varepsilon^2\cot^2r\,[\tfrac16 + \tfrac13P_2(\cos\theta)]\),
  with no off-diagonal term. This is the swept-sphere deformation of the
  round base with shells in tilting 3-planes,
  \(b = (\varepsilon/\sin^2r)\hat e_3\) (Corollary 7.5(2)), and the
  \(r\)-only \(\ell = 0\) part never obstructs.}
\item
  \emph{(Drift.) Write the metric as
  \(g_{rr} = 1 + 2\varepsilon\cos\theta + \varepsilon^2\mu(r)\) and
  \(g_{r\theta} = \varepsilon\beta(r)\sin\theta\), with the shells
  unchanged. The off-diagonal term is the one a drift of the centres
  carries in shell coordinates (Corollary 7.5(3)). The
  \(O(\varepsilon^2)\) residual is quadratic in \(\beta\). Its
  \(r\theta r\) component is \(-(\beta + \tan r)^2/\tan^2r\) times
  \(2\sin\theta\cos\theta/\sin^4r\): a perfect square, with its double
  root at \(\beta = -\tan r\), the value the drifting hypersurface
  carries. With \(\beta = -\tan r\) and \(\mu = \sec^2r\) every
  component vanishes.}
\end{enumerate}

\emph{Proof and scope.}

\begin{itemize}
\tightlist
\item
  \emph{Components.} They are computed with the full nonlinear chain in
  exact jets, at two radii and two angles, with the other five
  components zero (\texttt{test\_339} P1). The audit had recomputed all
  four (P1-X03).
\item
  \emph{Route 1.} It removes all components with one function, and its
  identification with the tilt is the exact expansion of Corollary
  7.5(2) (\texttt{test\_338} P4). That it removes every component
  through \(O(\varepsilon^2)\) is \texttt{test\_339} P2.
\item
  \emph{Route 2.} It is computed exactly, for \(s = 0, 1, 2, 3\) in
  \(\beta = -s\tan r\) (\texttt{test\_339} P3). The radial companion
  \(\mu\) does not enter the residual.
\item
  \emph{Interior shells.} The statement is on \(0 < r < \pi\), and route
  2 also needs \(\cos r \neq 0\): its \(\beta = -\tan r\) and
  \(\mu = \sec^2r\) are singular on the equator. Both \(\cos\theta\) and
  \(\cot^2r\) are singular at the poles, and nothing here is a smooth
  global deformation of \(S^3\). \(\square\)
\end{itemize}

The two routes are the two shellwise motions of Corollary 7.5. Second
order selects neither: it rigidifies the extension within each class.

\textbf{Theorem 7.7 (general bases).} \emph{Let
\(A^2dr^2 + \Phi^2\hat\gamma\) be a shell metric on an interval of the
positive branch, so that \(\alpha = \sqrt{A^2 - \Phi'^2} > 0\), and
suppose \(\Phi' \neq 0\) there. Give the drift of Corollary 7.5 the
radial modulation \(2\varepsilon A^2\cos\theta\): in shell coordinates
\(g_{rr} = A^2(1 + 2\varepsilon\cos\theta) + \varepsilon^2\mu\) and
\(g_{r\theta} = \varepsilon\beta\sin\theta\), with
\(\beta_{\rm pred} = -\Phi A^2/\Phi'\) and
\(\mu_{\rm pred} = A^4/\Phi'^2\). Let \(g(s)\) have
\(\beta = s\,\beta_{\rm pred}\), \(\mu = \mu_{\rm pred}\) and the shells
unchanged. Then}
\[F(g(s)) = -\varepsilon^2(1 - s)^2\,DF_{g_0}\Big(\frac{A^4}{\alpha^2}\cos^2\theta\,dr^2\Big) + O(\varepsilon^3).\]
\emph{So every \(O(\varepsilon^2)\) component is a constant multiple of
\((1 - s)^2\), with a double root at \(s = 1\), where \(g(1)\) is the
metric of the drifting hypersurface; and a change of the radial
coefficient by a function of \(r\) alone never obstructs.}

\emph{Proof.} Combine the drift and the tilt in one swept family, with
fixed shell labels and no rotation within the 3-planes:
\(a = \Phi\vec W = (\varepsilon sA^2/\Phi')\,\hat e_3\) and
\(b = (\varepsilon(1 - s)A^2/(\alpha\Phi))\,\hat e_3\). As in the proof
of Corollary 7.5,
\(R^{\mathsf T}\partial_rx = (a + \Phi'\hat n,\ \alpha + \Phi\,b\cdot\hat n)\),
so its metric \(\hat g(s)\) has the shells unchanged,
\(\hat g_{r\theta} = \Phi\,a\cdot\partial_\theta\hat n = \varepsilon s\beta_{\rm pred}\sin\theta\),
and
\[\hat g_{rr} = A^2 + 2\varepsilon A^2\cos\theta + \varepsilon^2\Big[s^2\frac{A^4}{\Phi'^2} + (1 - s)^2\frac{A^4}{\alpha^2}\cos^2\theta\Big].\]
For small \(\varepsilon\), \(\hat g(s)\) is realizable, so
\(F(\hat g(s)) = 0\), and
\[g(s) - \hat g(s) = -\varepsilon^2\Big[(s^2 - 1)\frac{A^4}{\Phi'^2} + (1 - s)^2\frac{A^4}{\alpha^2}\cos^2\theta\Big]dr^2.\]
A variation \(f(r)\,dr^2\) of the base keeps it a shell metric on the
positive branch, which is realizable (§7.1), so
\(DF_{g_0}(f\,dr^2) = 0\). Expanding \(F\) about \(\hat g(s)\),
\(F(g(s)) = DF_{g_0}(g(s) - \hat g(s)) + O(\varepsilon^3)\), which is
the formula. \(\square\)

The proof is an independent machine-assisted review's (Appendix V). The
combined family is checked symbolically (\texttt{test\_354} P5). The
same structure is checked in exact arithmetic on three disjoint
non-round bases, at eight base--radius pairs and three angular points,
and on two bases with \(\mathfrak D \equiv 0\): each
\(O(\varepsilon^2)\) component quadratic in \(s\), with a double root at
\(s = 1\), and the residual unchanged when \(\mu\) is rescaled or
removed with \(\beta\) frozen (\texttt{test\_340}).

If instead \(\beta\) and \(\mu\) are frozen at their values at the
point, the \((\Lambda - 2)\) families are unchanged. The \(\mathfrak D\)
family, however, acquires a simple root at \(s = 1\), with a second root
that varies from base to base. The freezing drops \(\beta'\), and only
the \(\mathfrak D\) family sees it. An earlier version reported that
frozen picture, a transversal zero on a general base, as a property of
the drift (Appendix C). On the round base
\(\beta_{\rm pred} = -\tan r\), which is Theorem G(2).

\hypertarget{intrinsically-round-shells}{%
\subsubsection{7.5 Intrinsically round
shells}\label{intrinsically-round-shells}}

The shells of Proposition 7.4 are round spheres of \(E^4\), and they are
umbilic in the hypersurface: with respect to the unit normal \(N\) of
the hypersurface, the second fundamental form restricted to a shell is
\(-(\hat n\cdot N)\,g_S/\Phi\). A shell can be intrinsically round
without being either.

\textbf{Theorem 7.8 (intrinsically round, not round).} \emph{Let
\((f(u), g(u))\) be a plane curve with \(f'^2 + g'^2 = 1\), and put}
\[X(r, u, \varphi) = \big(r\sqrt{1 - u^2}\cos\varphi,\ r\sqrt{1 - u^2}\sin\varphi,\ r f(u),\ \sqrt{1 - r^2} + r g(u)\big).\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Each shell \(r = \mathrm{const}\) is intrinsically a round
  2-sphere of radius \(r\), with \(u = \cos\theta\).}
\item
  \emph{If the curve is not a straight line, no shell lies in an affine
  3-plane, so no shell is a round sphere of \(E^4\).}
\item
  \emph{For \(f' = (1 - \omega^2u^2)/(1 + \omega^2u^2)\),
  \(g' = -2\omega u/(1 + \omega^2u^2)\) with \(\omega = \tfrac12\), the
  induced metric near \((r, u) = (\tfrac35, \tfrac35)\) has
  \(\mathbb M > 0\), on the convex branch, and its \(r\)-lines are not
  orthogonal to the shells. By Theorem A(3) \(X\) is its only
  realization, up to rigid motion. So this realizable metric has
  intrinsically round \(r\)-shells and is not, with these shells, the
  metric of a hypersurface swept by round 2-spheres.}
\end{enumerate}

\emph{At \(\omega = 0\), \((f, g) = (u, 0)\) and \(X\) is the unit
sphere.}

\emph{Proof.} (1) The shell is
\(r\big(\sqrt{1 - u^2}\cos\varphi, \sqrt{1 - u^2}\sin\varphi, f(u), g(u)\big)\)
translated, and its metric is
\(r^2\big[(u^2/(1 - u^2) + f'^2 + g'^2)\,du^2 + (1 - u^2)\,d\varphi^2\big] = r^2\big[du^2/(1 - u^2) + (1 - u^2)\,d\varphi^2\big]\).
(2) If \(a\cdot X = c\) on a shell, the \(\varphi\)-dependence forces
\(a_1 = a_2 = 0\), and then \(a_3f + a_4g\) is constant in \(u\), which
for a curve that is not a line forces \(a_3 = a_4 = 0\). A round
2-sphere of \(E^4\) spans an affine 3-plane. (3) The curve turns at the
rate \(2\omega/(1 + \omega^2u^2) \neq 0\). The signs of \(\mathbb M\)
and \(g_{ru} \neq 0\) are computed exactly at the point, so they hold
near it. On \(\mathcal U\) a realization is unique up to rigid motion
(Theorem A(3)), so every realization of the metric is \(X\), whose
shells are not round spheres. \(\square\)

So the answer to the question of round shells (§13, problem 2, in its
earlier form) is no in general. It is yes once the shells are written as
in §7.3, with orthogonal \(r\)-lines and a drifting Möbius chart on each
shell.

\textbf{Theorem 7.9 (the drifting Möbius chart).} \emph{Let}
\[g = \mathcal N^2\,dr^2 + \frac{\Phi^2}{E^2}\big(dp^2 + dq^2\big),\]
\emph{with \(E\), \(\hat n\) and \(\vec W\) as in §7.3,
\(H = \Phi' + \Phi\,\vec W\cdot\hat n\) and
\(\Psi = \sqrt{\mathcal N^2 - H^2} > 0\). Write \(m\) for the unit
normal of a shell within \(\Sigma\), \(A, B\) for shell directions, and
\(T_{AB}[\psi]\) for the trace-free Hessian of \(\psi\) on the unit
sphere. Then, at every amplitude,}
\[\mathbb M_{mm} = \frac{\Psi^2}{\mathcal N^2\Phi^2}, \qquad (\mathbb M_{AB})^{\rm tf} - \frac{(\mathbb M_{mA}\mathbb M_{mB})^{\rm tf}}{\mathbb M_{mm}} = \frac{\Psi}{\mathcal N^2}\,T_{AB}[\Psi],\]
\[(\tilde K_{AB})^{\rm tf} = -\frac{\Psi^3}{\mathcal N^4\Phi^2\sqrt{\det\mathbb M}}\,T_{AB}[\Psi].\]
\emph{So the shells are umbilic, \((\tilde K_{AB})^{\rm tf} = 0\), iff
\(T_{AB}[\Psi] = 0\), iff \(\Psi = \alpha(r) + \Phi\,b(r)\cdot\hat n\),
iff \(g\) is one of the swept-sphere metrics of Proposition 7.4.}

\emph{Proof.} Direct computation in the chart. \(T_{AB}[H] = 0\), since
\(H\) is a constant plus a first harmonic on each shell (Lemma 7.3), and
every term quadratic in the gradient of \(\Psi\) cancels between
\((\mathbb M_{AB})^{\rm tf}\) and
\((\mathbb M_{mA}\mathbb M_{mB})^{\rm tf}/\mathbb M_{mm}\). The kernel
of \(T_{AB}\) on the unit sphere is the constants and the first
harmonics, and with \(\Psi = \alpha + \Phi\,b\cdot\hat n\) the metric is
Proposition 7.4(1), realizable by Proposition 7.4(2). \(\square\)

\emph{Checks.} Theorem 7.8: the unit speed, the round shell metric,
\(g_{ru} = -306/2725 \neq 0\), \(\mathbb M\) on the convex branch, the
realizability tensor of §8 vanishing, and \(\mathbb M\) not proportional
to \(g\) on the shell, all in exact jets at the point, with the round
sphere (\(\omega = 0\)) as a control and two broken variants
(\texttt{test\_3012}). Theorem 7.9: the three identities,
\(T_{AB}[H] = 0\), and the swept-sphere \(\Psi\) realizable while a
non-swept one is not, exactly at finite amplitude, with the drift
removed and \(\Psi\) perturbed as controls (\texttt{test\_3013}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-degenerate-locus}{%
\subsection{8. The degenerate locus}\label{the-degenerate-locus}}

\(F\) is built from \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\)
and is undefined where \(\det\mathbb M = 0\). This section asks what can
be said there. Two polynomial forms of the equation remove the root and
the inverse. They show exactly what survives at \(\det\mathbb M = 0\),
and on realizable metrics the answer is: nothing that \(\mathbb M\) can
see.

\hypertarget{two-polynomial-forms}{%
\subsubsection{8.1 Two polynomial forms}\label{two-polynomial-forms}}

Put \(\mathbb P = \mathrm{adj}\,\mathbb M\), raised and lowered with
\(g\). By (2.3), on a realizable metric
\[\mathbb P = \mathrm{adj}\,\mathrm{adj}\,K = (\det K)\,K,\] Thomas's
identity (9.3). \(\mathbb P\) is polynomial in the curvature and even
under \(K \mapsto -K\). On \(\{\det\mathbb M > 0\}\),
\(\mathbb P = \sqrt{\det\mathbb M}\,\tilde K\), and \(\mathbb P\) is
positive definite iff \(\tilde K\) is definite (\texttt{test\_341} P1).

\textbf{Proposition 8.1 (two polynomial forms).} \emph{For every metric
\(g\) put}
\[\mathcal T(g) = 2(\det\mathbb M)\,\mathrm{Cod}(\mathbb P) - d(\det\mathbb M)\wedge\mathbb P, \qquad (d\varphi\wedge T)_{abc} = \partial_a\varphi\,T_{bc} - \partial_b\varphi\,T_{ac},\]
\[\mathcal R(g)_{ab}{}^d = \tfrac12\big(\partial_a\det\mathbb M\;\delta_b{}^d - \partial_b\det\mathbb M\;\delta_a{}^d\big) - \big((\nabla_a\mathbb M)\,\mathbb P\big)^d{}_b + \big((\nabla_b\mathbb M)\,\mathbb P\big)^d{}_a .\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\mathcal T\) is polynomial in the 3-jet of \(g\) and in
  \(g^{-1}\): of degree four in the curvature and one in its derivative.
  On \(\{\det\mathbb M > 0\}\),
  \(\mathcal T = 2(\det\mathbb M)^{3/2}F\).}
\item
  \emph{\(\mathcal R\) is polynomial of degree two in the curvature and
  one in its derivative. On \(\{\det\mathbb M > 0\}\),
  \(\mathcal R_{ab}{}^d = \sqrt{\det\mathbb M}\;F_{ab}{}^c\,\mathbb M_c{}^d\).}
\item
  \emph{So on \(\{\det\mathbb M > 0\}\), \(\mathcal T = 0\) iff
  \(\mathcal R = 0\) iff \(F = 0\), on both branches. Both third-order
  symbols are \(\sigma(F)\) composed with invertible algebraic maps, so
  Theorems B, C and D carry over to both on \(\mathcal U\).}
\item
  \emph{On a realizable metric both vanish everywhere, the degenerate
  locus included.}
\item
  \emph{For every metric, the nine components of \(\mathcal R\) satisfy
  the three linear identities \(\mathcal R_{ab}{}^b = 0\), which are the
  contracted Bianchi identity, and the cyclic identity
  \(\sum_{\mathrm{cyc}(a,b,c)}\mathcal R_{ab}{}^d\,\mathbb P_{dc} = 0\).}
\end{enumerate}

\emph{Proof.} Write \(\varphi = \sqrt{\det\mathbb M}\), so
\(\mathbb P = \varphi\tilde K\) and
\(2\varphi\,d\varphi = d\det\mathbb M\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  \(\mathrm{Cod}(\varphi T) = d\varphi\wedge T + \varphi\,\mathrm{Cod}\,T\)
  gives
  \(2\varphi^2\mathrm{Cod}(\varphi\tilde K) - 2\varphi\,d\varphi\wedge\varphi\tilde K = 2\varphi^3\mathrm{Cod}\,\tilde K\).
\item
  Differentiate \(\mathbb M\tilde K = \varphi\,\mathrm{Id}\):
  \(\mathbb M\,\nabla_a\tilde K = \partial_a\varphi\,\mathrm{Id} - (\nabla_a\mathbb M)\tilde K\).
  Antisymmetrise in \(a, b\) and multiply by \(\varphi\). Jacobi's
  formula
  \(\partial_a\det\mathbb M = \mathrm{tr}\big(\mathbb P\,\nabla_a\mathbb M\big)\)
  shows that \(\mathcal R\) is polynomial.
\item
  \(\mathbb M\) is invertible and \(\varphi > 0\) there. Derivatives of
  the factors are of lower order.
\item
  Where \(\det\mathbb M > 0\) this is (3). At a point of a realizable
  metric where \(\det\mathbb M = 0\), \(\det K = 0\), so
  \(\mathrm{rank}\,\mathbb M \leq 1\) by Proposition 8.2(1), and both
  forms vanish there by Proposition 8.2(2). No derivative of \(K\) is
  used.
\item
  Tracing over \(b = d\) leaves
  \(\big((\nabla_b\mathbb M)\,\mathbb P\big)^b{}_a = (\mathrm{div}\,\mathbb M)_c\,\mathbb P^c{}_a\),
  and \(\mathrm{div}\,\mathbb M = -\mathrm{div}\,G = 0\). Where
  \(\det\mathbb M > 0\),
  \(F_{abc} = \mathcal R_{ab}{}^d\,\mathbb P_{dc}/\varphi^3\), so the
  cyclic identity of \(\mathrm{Cod}\,\tilde K\) (Lemma 4.6(1)) gives the
  second. It is a polynomial identity in the jet that holds on an open
  set of jets, so it holds for every metric. \(\square\)
\end{enumerate}

\(\mathcal R\) has the bidegree of Rivertz's six equalities (§1), and
its six components have a tensor form. Dualise the antisymmetric pair,
as one passes from the Cotton tensor to the Cotton--York tensor:
\[W^{cd} = \tfrac12\,\epsilon^{cab}\,\mathcal R_{ab}{}^d, \qquad \mathcal R_{ab}{}^d = \epsilon_{cab}W^{cd}.\]
Then \(\epsilon_{ecd}W^{cd} = \mathcal R_{de}{}^d\), so the three trace
identities say exactly that \(W\) is symmetric: \(W(g)\) is a symmetric
tensor of bidegree \((2, 1)\) in the curvature and its derivative,
defined for every metric. The cyclic sum is totally antisymmetric, and
\(\epsilon^{abc}\sum_{\mathrm{cyc}}\mathcal R_{ab}{}^d\,\mathbb P_{dc} = 6\,\mathrm{tr}(W\mathbb P)\),
so the cyclic identity is the one scalar identity
\(\mathrm{tr}(W\mathbb P) = 0\), which leaves the five of Theorem C
(\texttt{test\_626}). The six components of \(W\) and Rivertz's six
equalities span the same space (Theorem 8.6).

Thomas clears the root by the same factor \((\det\mathbb M)^{3/2}\) as
\(\mathcal T\) (his §10). He then eliminates the unknown and arrives at
a resultant system, which has no principal symbol to compute.
\(\mathcal T\) and \(\mathcal R\) keep a tensor unknown. \emph{Checks:}
\texttt{test\_341} P2 for \(\mathcal T\), against \(F\) computed
independently on both branches. For \(\mathcal R\), \texttt{test\_331}:

\begin{itemize}
\tightlist
\item
  on a generic metric with \(\det\mathbb M > 0\),
  \(\mathcal R = \sqrt{\det\mathbb M}\,F\mathbb M\) exactly, with \(F\)
  computed independently and nonzero, together with the identities (5);
\item
  \(\mathcal R = 0\) on two realizable metrics, one of them non-umbilic;
\item
  \(\mathcal R\) at the rank-one and rank-two points of §8.2.
\end{itemize}

\hypertarget{at-detmathbb-m-0}{%
\subsubsection{\texorpdfstring{8.2 At
\(\det\mathbb M = 0\)}{8.2 At \textbackslash det\textbackslash mathbb M = 0}}\label{at-detmathbb-m-0}}

\textbf{Proposition 8.2.} \emph{Let \(\det\mathbb M(p) = 0\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Rank of the adjugate.) \(\mathrm{rank}\,\mathrm{adj}\,K\) is 3,
  1 or 0 as \(\mathrm{rank}\,K\) is 3, 2 or at most 1. So a rank-2
  \(\mathbb M\) is never \(\mathrm{adj}\,K\), and on a realizable metric
  \(\det\mathbb M(p) = 0\) forces
  \(\mathrm{rank}\,\mathbb M(p) \leq 1\):}
  \[\mathrm{rank}\,K = 2 \iff \mathrm{rank}\,\mathbb M = 1, \qquad \mathrm{rank}\,K \leq 1 \iff \mathbb M = 0.\]
\item
  \emph{(Rank at most one.) If \(\mathrm{rank}\,\mathbb M(p) \leq 1\),
  then \(\mathbb P(p) = 0\), \(d(\det\mathbb M)(p) = 0\) and
  \(\mathcal T(p) = \mathcal R(p) = 0\). Both forms are silent at every
  such point, whatever the rank nearby.}
\item
  \emph{(Non-realizable points, where the forms are not vacuous.) If
  \(\mathrm{rank}\,\mathbb M(p) = 2\), with kernel spanned by a unit
  vector \(v\) and nonzero eigenvalues \(m_1, m_2\), then
  \(\mathbb P(p) = m_1m_2\,v\otimes v \neq 0\) and}
  \[\mathcal T(p) = -\,m_1m_2\,d(\det\mathbb M)\wedge v^\flat\otimes v^\flat .\]
  \emph{So \(\mathcal T(p) = 0\) iff \(d(\det\mathbb M)(p)\) is parallel
  to \(v^\flat\). This is a genuine first-order condition, which a
  rank-2 point of a metric can fail.}
\end{enumerate}

\emph{Proof.} (1) In an eigenframe,
\(\mathrm{adj}\,\mathrm{diag}(k_1, k_2, k_3) = \mathrm{diag}(k_2k_3, k_1k_3, k_1k_2)\).
(2) \(\mathbb P(p) = \mathrm{adj}\,\mathbb M(p) = 0\), and by Jacobi's
formula
\(d(\det\mathbb M)(p) = \mathrm{tr}\big(\mathbb P(p)\,\nabla\mathbb M(p)\big) = 0\).
Every term of \(\mathcal T\) and \(\mathcal R\) carries an
undifferentiated factor \(\det\mathbb M\), \(d\det\mathbb M\) or
\(\mathbb P\) (\texttt{test\_344} P3, at points of rank one and zero
with rank two or more nearby).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  At \(p\) the first term of \(\mathcal T\) vanishes, and the second is
  \(d(\det\mathbb M)\wedge\mathbb P\). \(\square\)
\end{enumerate}

\emph{Example.} \(g = dr^2 + (1 + r + r^3)^2dx^2 + (1 + r + r^2)^2dy^2\)
at \(r = 0\) has:

\begin{itemize}
\tightlist
\item
  \(\mathbb M = \mathrm{diag}(-1, -2, 0)\), so \(\det\mathbb M = 0\);
\item
  \(\partial_r\det\mathbb M = -12\);
\item
  \(\mathbb P = \mathrm{diag}(0, 0, 2)\);
\item
  \(\mathcal T_{ryy} = 24\), the only nonzero component up to
  antisymmetry in the first two indices;
\item
  \(\mathcal R_{rx}{}^x = -6\) and \(\mathcal R_{ry}{}^y = 6\),
  likewise.
\end{itemize}

\(v = \partial_y\) is not parallel to \(d(\det\mathbb M) = -12\,dr\).
Both forms are genuine conditions at a rank-two point, and they are
different polynomial extensions of \(F\) there. The example is the
audit's, rebuilt here (\texttt{test\_329} P1--P2; \texttt{test\_331}
P3).

\emph{The symbol near the locus.} On \(\mathcal U\) the symbol of \(F\)
uses \((D\,\mathrm{adj}_K)^{-1}\). By Lemma 4.1(2) its kernel condition
can be written without the inverse, as
\(\sigma_2(D\mathbb M)(\xi)h \in \mathrm{span}\{D\,\mathrm{adj}_K(\xi\otimes\xi)\} = \mathrm{span}\{\mathrm{adj}_2Q_\xi\}\).
That condition is polynomial in \(K\) and defined at \(\det K = 0\). It
describes \(F\)'s kernel, not the symbols of \(\mathcal T\) and
\(\mathcal R\), which vanish identically where
\(\mathrm{rank}\,\mathbb M \leq 1\). Approaching the locus, the rank of
\(\sigma(\xi)\) stays 2 (checked down to \(k_3 = 10^{-6}\)). What
degenerates is the constant. On the family
\(K = \mathrm{diag}(1, 2, k_3)\), on TT the largest singular value grows
like \(1/k_3\) at every covector; the smallest stays bounded at
covectors orthogonal to the direction whose principal curvature
vanishes, and grows like \(1/k_3\) at the others; so their ratio grows
like \(1/k_3\) exactly at those orthogonal covectors (\texttt{test\_341}
P3). That describes this family, not every approach to the locus. On
\(K = \mathrm{diag}(-1, 1, -t)\) the covector \(e_3\), along the
vanishing direction, is TT-characteristic for every \(t > 0\), since
\(k_1 + k_2 = 0\), so the TT slice has a kernel there however small
\(t\) is (Theorem B(2); \texttt{test\_354} P6).

\hypertarget{the-rank-one-branch}{%
\subsubsection{8.3 The rank-one branch}\label{the-rank-one-branch}}

On an open set where \(\mathrm{rank}\,K = 2\), Proposition 8.2(1) gives
\(\mathbb M = \mu\,v\otimes v\) with \(\mu = k_1k_2 = R/2\) and \(v\)
spanning \(\ker K\), the direction of relative nullity.

\textbf{Proposition 8.3 (the rank-one Einstein tensor).} \emph{Let
\((\Sigma^3, g)\) be any Riemannian three-manifold with
\(-G = \mu\,v\otimes v\) on an open set, \(\lvert v\rvert = 1\),
\(\mu \neq 0\). Then the contracted Bianchi identity splits as}
\[\nabla_a(\mu v^a) = 0, \qquad \nabla_vv = 0.\] \emph{So the integral
curves of \(v\) are geodesics, and \(\mu\,dV\) is conserved along them.}

\emph{Proof.}
\(0 = \nabla^a(\mu v_av_b) = \nabla^a(\mu v_a)\,v_b + \mu\,\nabla_vv_b\).
Contract with \(v^b\) and use \(v^b\nabla v_b = 0\), which gives the
first equation. The second follows because \(\mu \neq 0\). \(\square\)

For a hypersurface this recovers, from the intrinsic geometry alone, the
classical fact that the leaves of relative nullity are totally geodesic.
On the cone over a Clifford torus,
\(\mathbb M = \mathrm{diag}(-1/t^2, 0, 0)\): \(\partial_t\) is geodesic,
\(\mathrm{div}(\mu\,\partial_t) = 0\), and \(\mathcal T\) and
\(\mathcal R\) vanish identically (\texttt{test\_329} P3--P4;
\texttt{test\_331} P4). The split itself is checked at a point for
general \(\mu\) and \(v\) (\texttt{test\_342} Q1--Q2).

\textbf{Theorem 8.4 (the Codazzi block system).} \emph{On a rank-one
region, let \((e_1, e_2)\) be an orthonormal frame of \(v^\perp\),
parallel along \(v\) (possible because \(v\) is geodesic, so parallel
transport along \(v\) preserves \(v^\perp\)), and
\(B_{ab} = \langle e_b, \nabla_{e_a}v\rangle\). \(B\) is intrinsic,
since \(v\) is an eigenvector of the Einstein tensor. For a symmetric
\(K\) with \(Kv = 0\) and block \(K_\perp\) on \(v^\perp\), the Gauss
and Codazzi equations are equivalent to}
\[\det K_\perp = \mu, \qquad BK_\perp = K_\perp B^{\mathsf T}, \qquad \nabla_vK_\perp = -BK_\perp,\]
\emph{together with the two Codazzi equations along \(v^\perp\). Where
the first two are independent they leave one free parameter of the two
that \(\mathbb M\) leaves, the ratio \(k_1/k_2\) and the principal
angle. Where \(B\) is scalar, as on the cone over a Clifford torus
(\(B = I/t\)), the second is automatic and both remain, before the
differential equations are imposed. The trace of the third is, by
Jacobi's formula, \(v(\ln\lvert\mu\rvert) = -\mathrm{tr}\,B\), which is
Proposition 8.3's conservation law again.}

\emph{Proof.} Contract Codazzi with \(v\) and use \(Kv = 0\):
\((\nabla_aK)(e_b, v) = -(BK)_{ab}\). Symmetry in \(a, b\) gives the
second equation, and the transport along \(v\) gives the third.
\(\square\)

Two consequences:

\begin{itemize}
\tightlist
\item
  Equal principal curvatures force \(B\) to be symmetric, so the leaves
  of \(v^\perp\) have no twist.
\item
  A nonzero pure rotation of the rulings (\(B\) skew, \(B \neq 0\))
  forces \(\mathrm{tr}\,K_\perp = 0\), because then
  \(BK_\perp + K_\perp B = (\mathrm{tr}\,K_\perp)B\) must vanish. So
  \(\mu = \det K_\perp < 0\) there.
\end{itemize}

On the cone over a Clifford torus all three equations hold exactly, with
\(B = I/t\) and \(K_\perp = \mathrm{diag}(\tan\alpha, -\cot\alpha)/t\)
(\texttt{test\_342} P1--P5).

\textbf{Corollary 8.5 (what \(F\), \(\mathcal T\) and \(\mathcal R\) see
on the degenerate locus).}

\begin{itemize}
\tightlist
\item
  On a rank-one region of a realizable metric, \(F\) is \(0/0\), and
  \(\mathcal T\) and \(\mathcal R\) vanish identically. Everything
  \(\mathbb M\) determines there is \((\mu, v)\). Realizability passes
  to the block system of Theorem 8.4, which is the Sbrana--Cartan
  system.
\item
  Generic hypersurfaces with an open rank-two region are rigid there.
  The isometrically deformable ones form the four classes of Sbrana
  (1909) and Cartan (1916): surface-like, ruled, continuous and
  discrete. For the modern treatment see Dajczer, Florit and Tojeiro
  (1998) and Dajczer and Tojeiro (2019). The classification describes
  the \textbf{deformable} subfamilies, not every rank-two hypersurface.
  These classes are invisible to \(F\), \(\mathcal T\) and
  \(\mathcal R\), and visible to the block system.
\item
  Across a \emph{seam}, where one principal curvature passes through
  zero, \(\tilde K\) flips sign while
  \(K = \mathrm{sign}(\det K)\,\tilde K\) stays continuous. So \(K\) is
  fixed on the seam from either side, and the block system is needed
  only for an open rank-two region (\texttt{test\_342} P6).
\end{itemize}

\emph{Proof.} The first item is Proposition 8.2(2) with Theorem 8.4. The
second is the cited classification. The third is Theorem A(3) on each
side. \(\square\)

\hypertarget{rivertzs-equalities}{%
\subsubsection{8.4 Rivertz's equalities}\label{rivertzs-equalities}}

Rivertz's six equalities \(r_1, \ldots, r_6\) are polynomials of
bidegree \((2, 1)\) in the components \(R_{ijkl}\) of the curvature and
\(S_{ijklm} = (\nabla_mR)_{ijkl}\) of its derivative (Rivertz 1999).
Agaoka and Hashinaga (2022) print \(r_1\) and \(r_2\) in their
introduction, and show that \(r_1\) generates a six-dimensional
\(GL(3)\)-irreducible space of such polynomials, of which
\(r_1, \ldots, r_6\) are a basis (their Remark 4.13(2)).

\textbf{Theorem 8.6 (Rivertz's equalities span \(W\)).} \emph{At a
point, in an orthonormal frame, the six components of \(W\) and
Rivertz's six polynomials span the same six-dimensional space of
polynomials in the 3-jet of the metric. Each \(r_a\) is a constant
linear combination of the \(W^{cd}\), and each \(W^{cd}\) of the
\(r_a\).}

\emph{Proof.} Parametrise the 3-jet at a point by the six components of
\(R\) and the eighteen of \(S\), cut to fifteen by the second Bianchi
identity. The six \(W^{cd}\) are linearly independent polynomials, and
\(r_1\) and \(r_2\) each lie in their rational span. The images of
\(r_1\) and \(r_2\) under the six relabellings of the frame span six
dimensions. A relabelling is a permutation matrix, in \(GL(3)\), so the
images lie in \(\langle r_1, \ldots, r_6\rangle\). That space is
six-dimensional, so the images span it. They also lie in
\(\langle W\rangle\), which is six-dimensional too. \(\square\)

So \(\mathcal R\) is Rivertz's system in tensor form, and
\(\mathrm{tr}(W\mathbb P) = 0\) is the one relation among its
components. The reason is Agaoka and Hashinaga's Propositions 4.9 and
4.11. They write the Rivertz polynomials as \(\lvert A_0\rvert\) times a
tensor \(h^0\), and the Codazzi defect of their Gauss solution
\(\alpha^0\) as \(-(\alpha^0h^0)/\lvert A_0\rvert\). Here
\(\alpha^0 = \tilde K\) and
\(\lvert A_0\rvert = \det\tilde K = \sqrt{\det\mathbb M}\), and
\(\tilde K\mathbb M = \sqrt{\det\mathbb M}\), so Proposition 8.1(2)
makes \(W\) a constant multiple of \(\sqrt{\det\mathbb M}\,h^0\).
Representation theory alone does not decide the theorem.
\((\mathrm{tr}\,\mathbb M)^2\) times the Cotton--York tensor is another
symmetric tensor of the same bidegree, natural under \(O(3)\), and it is
not in \(\langle W\rangle\).

\emph{Checks} (\texttt{test\_640}). On hypersurface jets, with
\(\beta = \nabla\alpha\) totally symmetric, \(W\), \(r_1\) and \(r_2\)
vanish; with \(\beta\) not totally symmetric they do not (P1). The span,
symbolically (P2). The relabellings (P3). The Cotton--York control (P4).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-chiral-form}{%
\subsection{9. The chiral form}\label{the-chiral-form}}

Let \((e_1, e_2, e_3, N)\) be an adapted frame along a hypersurface,
with coframe \(\theta^i\). The flat connection of \(E^4\) restricts to
an \(\mathfrak{so}(4)\)-valued 1-form \(\Omega\). Its tangential block
is the Levi-Civita connection \(\omega_{ij}\) of \(g\), and its normal
block is the shape operator, \(\Omega_{Ni} = K_{ij}\theta^j\). In
Euclidean signature
\(\mathfrak{so}(4) = \mathfrak{su}(2)_+\oplus\mathfrak{su}(2)_-\) splits
into two commuting \textbf{real} halves. Write \(A^\pm\) for the two
parts of \(\Omega\). In components, \(A^{\pm\,i} = \Gamma^i \pm K^i\),
with \(\Gamma^i = \tfrac12\epsilon^{ijk}\omega_{jk}\) and
\(K^i = K_{ij}\theta^j\).

For any metric \(g\) and any symmetric \(K\), define \(\Omega\) by the
same formulas. It is then an \(\mathfrak{so}(4)\)-connection on
\(T\Sigma\oplus\mathbb R\), and need not be flat. We write \(F_A\) for
the curvature of a connection \(A\); the subscript distinguishes it from
the operator \(F\).

\textbf{Theorem 9.1 (Gauss and Codazzi as chiral flatness).}
\emph{\([A^+, A^-] = 0\), and the curvatures of the two halves are}
\[F_{A^\pm} = \mathcal G \pm \mathcal C,\] \emph{where \(\mathcal G\) is
the \(\mathfrak{su}(2)\)-dual of the Gauss residual
\(R_{ij} - K^i\wedge K^j\), and \(\mathcal C = d_\Gamma K\), the dual of
the Codazzi residual. So \((g, K)\) satisfies the Gauss and Codazzi
equations iff both chiral connections are flat.}

\emph{Proof.} The curvature of \(\Omega\) is
\(d\Omega + \Omega\wedge\Omega\). Its tangential block is the Gauss
residual and its mixed block the Codazzi residual. Projecting onto the
two \(\mathfrak{su}(2)\) ideals gives the even and odd parts.
\(\square\)

Theorem 9.1 is the connection form of Lawn and Roth's spinorial
characterization of hypersurfaces of \(\mathbb R^4\) (Lawn and Roth
2010), as Proposition 9.4 makes explicit.

\textbf{Corollary 9.2.} \emph{On \(\mathcal U\), take \(K = \tilde K\).
Then \(\mathcal G = 0\) identically (Theorem A(2)), so}
\[F_{A^\pm} = \pm\,F(g), \qquad F(g) = \tfrac12\big(F_{A^+} - F_{A^-}\big).\]
\emph{The realizability operator is half the difference of the two
chiral curvatures, which are equal and opposite.}

\textbf{Proposition 9.3 (reversing the normal swaps the halves).}
\emph{Under \(N \mapsto -N\), \(K \mapsto -K\) and
\(\Omega \mapsto R\,\Omega R\) with \(R = \mathrm{diag}(1,1,1,-1)\),
which exchanges \(A^+\) and \(A^-\). On \(\mathcal U\) this is the
branch involution \(\tilde K \mapsto -\tilde K\) of Theorem A(3).}

\textbf{Proposition 9.4 (spinors).} \emph{Let \(\Sigma\) be spin, with
Clifford multiplication normalised by
\(X\cdot X\cdot = -\lvert X\rvert^2\), and let \(K\) be symmetric. For
one choice of orientation of \(T\Sigma\oplus\mathbb R\), the connections
that \(A^+\) and \(A^-\) induce on the spinor bundle are}
\[\nabla^\pm_X = \nabla_X \mp \tfrac12K(X)\cdot ,\] \emph{(the other
orientation exchanges them), and the curvature of \(\nabla^\pm\) is the
image of \(F_{A^\pm}\). Hence:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{A nonzero \(\nabla^\pm\)-parallel spinor exists near a point iff
  \(F_{A^\pm} = 0\) there.}
\item
  \emph{(Lawn and Roth 2010.) \((g, K)\) satisfies the Gauss and Codazzi
  equations iff it carries nonzero parallel spinors for both
  \(\nabla^+\) and \(\nabla^-\). If \(K\) is Codazzi, one of them
  suffices: then \(F_{A^+} = F_{A^-} = \mathcal G\).}
\item
  \emph{For \(g \in \mathcal U\) and \(K = \tilde K(g)\),
  \(F_{A^\pm} = \pm F(g)\). So, on a simply connected \(\Sigma\), \(g\)
  is realizable iff it carries one nonzero spinor with
  \(\nabla_X\psi = \tfrac12\tilde K(X)\cdot\psi\), iff it carries one
  with the opposite sign. No Codazzi hypothesis is needed, because
  \(\tilde K\) solves the Gauss equation by construction.}
\end{enumerate}

\emph{Proof.} Under
\(\mathfrak{so}(4) = \mathfrak{su}(2)_+\oplus\mathfrak{su}(2)_-\) each
half-spin representation is trivial on one ideal. Restricted to
\(\mathfrak{so}(3)\) both are the spin representation, and the mixed
generators act as \(\pm\tfrac12e_i\cdot\), with opposite signs on the
two halves. So the connection that \(\Omega\) induces on a half-spin
bundle is \(\nabla \mp \tfrac12K\cdot\), and it depends only on
\(A^\pm\). Its curvature is the image of \(F_{A^\pm}\), because the
representation is a Lie algebra homomorphism.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  The image of a nonzero element of \(\mathfrak{su}(2)\) is \(v\cdot\)
  with \(v \neq 0\), and \((v\cdot)^2 = -\lvert v\rvert^2\). So it is
  invertible, and annihilates no nonzero spinor. A parallel spinor
  forces the curvature to annihilate it. Conversely, a flat
  \(\nabla^\pm\) has a two-dimensional space of local parallel spinors.
\item
  is Theorem 9.1 with (1). When \(\mathcal C = 0\), both curvatures
  equal \(\mathcal G\).
\item
  is Corollary 9.2 with (1). Simple connectivity makes local parallel
  spinors global. \(\square\)
\end{enumerate}

These spinors are the generalized Killing spinors of Bär, Gauduchon and
Moroianu (2005). Their theorem embeds a metric that carries one, for a
Codazzi tensor, in a Ricci-flat manifold with a parallel spinor. By (2),
in dimension three that ambient manifold is flat near \(\Sigma\), as
Lawn and Roth also note. The Dirac operator sees less. With the
convention above, \(\sum_ie_i\cdot K(e_i)\cdot = -\mathrm{tr}\,K\), so
\(D\psi = \mp\tfrac12(\mathrm{tr}\,K)\psi\) for a
\(\nabla^\pm\)-parallel \(\psi\). The sign depends on the Clifford
convention; only \(\mathrm{tr}\,K\) appears.

\textbf{Remark 9.5 (why the split is real).} In Euclidean signature
\(\mathrm{Spin}(4) = SU(2)\times SU(2)\) has two real factors, so
\(A^\pm\) are real connections. For spacelike hypersurfaces of
\(\mathbb R^{3,1}\) the structure algebra is
\(\mathfrak{so}(3,1) \cong \mathfrak{sl}(2,\mathbb C)\), which does not
split over \(\mathbb R\): its two halves are complex conjugates, and the
analogous connection is complex. That complex connection is the
self-dual connection of Ashtekar (1986).

\emph{Checks.} All exact. Theorem 9.1 is checked on a generic metric
with a generic \(K\), with the Gauss and Codazzi blocks computed
separately. On the paraboloid \(z = \lvert x\rvert^2/2\) in
\(\mathbb R^4\) both halves are flat, and \(1.1K\) breaks Gauss alone.
Corollary 9.2 is checked on a non-realizable metric with
\(K = \tilde K\), and Proposition 9.3 directly (\texttt{test\_343}). For
Proposition 9.4 (\texttt{test\_334}):

\begin{itemize}
\tightlist
\item
  the two half-spin representations;
\item
  the spinor curvature as the image of \(F_{A^\pm}\), with Gauss and
  Codazzi computed separately;
\item
  parallel spinors of both signs on the paraboloid;
\item
  Killing spinors on the round \(S^3\), and none for
  \(K = 2\,\mathrm{Id}\);
\item
  the Dirac identity.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{where-the-problem-sits-not-load-bearing}{%
\subsection{10. Where the problem sits (not
load-bearing)}\label{where-the-problem-sits-not-load-bearing}}

The classical programmes that settle local realizability in codimension
one do not reach \(n = 3\):

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
programme
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
requires
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
at \(n = 3\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Thomas (1936, §6): Codazzi follows from Gauss & second fundamental form
of rank \(\geq 4\) & the rank is at most 3 \\
Vilms (1977), via Chow (1949) & \(n \geq 5\) & not reached \\
conformal deformation of hypersurfaces (Cartan 1917), a related rigidity
theory & \(n \geq 5\) & not reached \\
\end{longtable}

This is not an accident. The Gauss equation has \(n^2(n^2-1)/12\)
components and \(K\) has \(n(n+1)/2\). The difference is
\[\frac{n^2(n^2 - 1)}{12} - \frac{n(n+1)}2 = \frac{n(n-3)(n+1)(n+2)}{12},\]
which vanishes only at \(n = 3\). Equivalently, \(\dim\Lambda^2 = n\)
only at \(n = 3\), and Hodge duality identifies the curvature operator
on \(\Lambda^2\) with an endomorphism of \(T\Sigma\). At \(n = 3\) that
endomorphism is \(\mathbb M\): in an eigenframe of \(K\) the curvature
operator is \(e_i\wedge e_j \mapsto k_ik_j\,e_i\wedge e_j\), and its
eigenvalues are the diagonal of \(\mathrm{adj}\,K\). Vilms's determinant
condition (his Theorem 3(ii)) is then the gate \(\det\mathbb M > 0\).
Fodor (2019) reaches the same sign structure through the logarithm of
the curvature operator.

Thomas's rank condition is what makes Codazzi \textbf{redundant} in
higher dimensions, not what makes the criterion \textbf{statable}. For
\(n \geq 4\) with rank at least 4, Codazzi follows from Gauss. At
\(n = 3\) it is independent, and that independence is the subject of
this paper.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{regularity-not-load-bearing}{%
\subsection{11. Regularity (not
load-bearing)}\label{regularity-not-load-bearing}}

\(F\) needs three derivatives of the metric: two for \(\mathbb M\) and
one for \(\mathrm{Cod}\). This is a different question from the
thresholds of isometric embedding, which concern immersions of low
regularity:

\begin{itemize}
\tightlist
\item
  In codimension one, \(C^{1,\alpha}\) isometric immersions are
  flexible, in the sense of the \(h\)-principle (Gromov 1986), for
  \(\alpha < 1/(1 + n^2 - n)\), which is \(1/7\) at \(n = 3\) (Cao,
  Hirsch and Inauen 2025). This improves Borisov's \(1/(1 + n(n+1))\)
  (Borisov 1965, 2004; Conti, De Lellis and Székelyhidi 2012).
\item
  For positively curved surfaces in \(\mathbb R^3\) they are rigid for
  \(\alpha > 2/3\) (Borisov 1959; Conti, De Lellis and Székelyhidi
  2012). Smooth codimension-one immersions are not rigid in general: a
  cylinder over a plane curve bends, and §8 meets the deformable
  hypersurfaces of Sbrana and Cartan.
\item
  For surfaces in \(\mathbb R^3\) the critical exponent is conjectured
  to be \(1/2\).
\end{itemize}

The results of this paper are statements at classical regularity.

\textbf{Observation 11.1 (the chiral form's Gauss part).} In Theorem
9.1, for the given smooth metric, \(\mathcal C = d_\Gamma K\) is linear
in \(K\) and passes to weak limits. The nonlinearity of \(\mathcal G\)
is \(K\wedge K\), the \(2\times2\) minors of \(K = d\nu\): the Jacobian
of the Gauss map \(\nu\). For an immersion of class \(C^{1,\alpha}\),
\(\nu \in C^{0,\alpha}\). Its \(2\times2\) minors
\(d\nu^a\wedge d\nu^b = d(\nu^a\,d\nu^b)\) are defined as distributions,
and depend continuously on \(\nu\) in \(C^{0,\alpha}\), exactly when
\(\alpha > 1/2\) (Brezis and Nguyen 2011, sharp), the exponent
conjectured for surfaces. Whether the full chiral system has a weak
formulation at the same threshold is not settled here: reading \(K\) as
a tangent tensor goes through the immersion's frame, which is only
\(C^{0,\alpha}\).

This is an observation about where the Gauss part can be read, not a
rigidity or flexibility theorem. The estimate that would make it one is
not attempted here.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{higher-dimensions-not-load-bearing}{%
\subsection{12. Higher dimensions (not
load-bearing)}\label{higher-dimensions-not-load-bearing}}

For a hypersurface \(\Sigma^n \subset E^{n+1}\), write \(T_m\) for the
Newton transformations of \(K\). Then
\[\mathrm{adj}\,K = T_{n-1}, \qquad -G = T_2,\] in every dimension, and
the even-order \(T_{2k}\) are intrinsic, being polynomial in the
curvature (Reilly 1973; Labbi 2007). For odd \(n\), \(T_{n-1}\) is
therefore intrinsic. On \(\{\det T_{n-1} > 0\}\) the tensor
\[\tilde K = (\det T_{n-1})^{1/(n-1)}\,T_{n-1}^{-1}\] satisfies
\(\mathrm{adj}\,\tilde K = T_{n-1}\).

For \(n \geq 5\) this is a \textbf{contracted} identity, not the Gauss
equation. The Riemann tensor has more components than \(T_{n-1}\)
carries, and equality of the contracted quantities does not give
\(R = \tilde K\wedge\tilde K\). Full Gauss is a further algebraic
condition on the metric. At \(n = 3\) the two coincide, because the
Riemann tensor is determined by the Einstein tensor and
\(T_2 = T_{n-1}\). For even \(n\), \(\mathrm{adj}\,K\) changes sign with
\(K\) and is not intrinsic. So the reduction of §3 is special to
\(n = 3\), and the higher analogue of \(F\) is an operator on the
metrics satisfying the extra algebraic conditions. It is not developed
here.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{13. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Local structure near \(\gamma\).} The equivariant
  implicit-function construction that Theorem E(5) makes available: a
  manifold chart for the realizable set modulo diffeomorphisms (the
  Ebin--Marsden half).
\item
  \textbf{Round shells} (answered in §7.5). A realizable metric whose
  \(r\)-shells are intrinsically round spheres need not be the metric of
  a hypersurface swept by round 2-spheres (Theorem 7.8). With orthogonal
  \(r\)-lines and Möbius shell charts, its shells are umbilic exactly
  when it is (Theorem 7.9).
\item
  \textbf{Quantitative realizability.} If \(F(g)\) is small, is \(g\)
  close to a realizable metric? The relevant apparatus is the rigidity
  theory of non-Euclidean elasticity, for instance Kupferman, Maor and
  Shachar (2019). Theorem E(4) gives the linear answer at \(\gamma\), on
  TT.
\item
  \textbf{Coercive estimates off umbilics.} An elliptic estimate for
  \(F\) in the gauge \(\mathrm{div}\,h = 0\),
  \(\langle h, \tilde K\rangle = 0\) of Corollary 4.2(2), on both
  branches. TT-characteristic covectors are no obstruction to it.
\item
  \textbf{Higher dimensions.} The operator built on \(T_{n-1}\) for odd
  \(n \geq 5\), on the metrics where full Gauss holds (§12), and whether
  its linearisation at the round \(S^n\) factorises as in Theorem E.
\item
  \textbf{Attribution.} Rosenson (1940, 1941, 1943), cited by Vilms as a
  further solution of Gauss and Codazzi, has not been read here. If it
  contains the polynomial form of §8.1, the attribution there changes.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result is reproduced by at least one of the scripts
deposited with this paper. These are tests 325--327, 329--344, 354,
625--627, 629, 640, 666, 3001, 3012 and 3013, with their library
\texttt{ratjets.py} and a run log, at DOI 10.5281/zenodo.23765514. Each
script states its expectations before computing and exits non-zero on
any failure. Where a check had to be re-posed after its first run, the
script records the first run, what failed and why. Arithmetic is exact
(rational, symbolic, or exact algebraic) except where the index says
floating point. A few zero tests on exact algebraic expressions fall
back to evaluation at 60 digits, as the scripts state. The numbering
continues that of the author's archive (concept DOI
10.5281/zenodo.21264118). Earlier archive scripts that covered the same
results are superseded for this paper; the bundle's README lists them.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3902}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.0610}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.5488}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\det D\,\mathrm{adj}_K = -2(\det K)^2\) & §2.4 & \texttt{test\_330} P1
(symbolic) \\
Theorem A & §3 & \texttt{test\_335} P1--P4 (symbolic);
\texttt{test\_330} P2 \\
Example 3.3 (Flamm) & §3 & \texttt{test\_330} P3 \\
Lemma 4.1 & §4 & \texttt{test\_326} P1 (symbolic) \\
The symbol (4.1) against the full nonlinear operator & §4 &
\texttt{test\_335} P5 (both branches) \\
Theorem B(1): rank, kernel & §4 & \texttt{test\_325} P1;
\texttt{test\_332} P3; with Lemma 4.1, \texttt{test\_326} P1 \\
Theorem B(2): the TT criterion and the counterexample & §4 &
\texttt{test\_325} P2 (floating point, with the exact counterexample) \\
Corollary 4.2 & §4 & \texttt{test\_332} P3 \\
Corollary 4.2a (\(R \ge 0 \implies\) TT-admissible) & §4 & proof;
\texttt{test\_666} P1--P4 (symbolic, \(2\times 10^5\) samples, controls,
static leaves) \\
Lemma 4.6 & §4 & \texttt{test\_325} P6 \\
Theorem C(2): five conditions at every nondegenerate \(K\) & §4 &
\texttt{test\_332} P1 (symbolic); \texttt{test\_325} P3 (floating
point) \\
Theorem C(3)--(4): Cartan's test, \(\dim g_q\), \(g_q = M_K^q\) & §4 &
proof; its identities, the reconstruction of \(g_3\), three further
\(K\) and the fifteen functionals, \texttt{test\_354} P1--P4;
\texttt{test\_332} P2 (exact, sixteen \(K\)); \texttt{test\_325} P4--P5,
\texttt{test\_326} P2--P3 (floating point, \(q \leq 9\) at two \(K\));
flag bounds \texttt{test\_344} P4 \\
The Kulkarni--Nomizu determinant & §4 & \texttt{test\_326} P4
(symbolic) \\
Theorem D & §5 & proof; \texttt{test\_335} P5 \\
Theorem E(1) & §6 & \texttt{test\_327} P1--P2 \\
Theorem E(2)--(3) & §6 & \texttt{test\_336} P1 (operator identity on TT
jets), P2; the local trace-free Codazzi tensor, \texttt{test\_354} P6 \\
Theorem E(4) & §6 & \texttt{test\_336} P2 (level 3) \\
Theorem E(5) & §6 & proof; \texttt{test\_336} P3 (the augmented
symbol) \\
Remark 6.1: \(DF_\gamma = DC_\gamma\) & §6 & proof; \texttt{test\_625}
P1--P2 (exact) \\
Remark 6.1: the curl spectrum, the intertwiner, the exact sequence & §6
& proof; \texttt{test\_629} P1 (floating point, the representation
exact), P2 (exact) \\
Remark 6.1: \(\zeta(0) = 10\), its scope, the determinant & §6 &
\texttt{test\_336} P4; \texttt{test\_333} \\
Remark 6.1: why ten, the sector counts & §6 & proof; \texttt{test\_627}
P1--P5 \\
Proposition 6.2 & §6 & \texttt{test\_327} P4; \texttt{test\_336} P5 \\
Proposition 6.3 & §6 & \texttt{test\_327} P3 \\
Theorem F & §7 & \texttt{test\_337} P1--P7; the components of
\(\mathbb M_1\), \texttt{test\_344} P2 \\
Proposition 7.1 & §7 & \texttt{test\_337} P4, P8, P9 \\
Lemma 7.3; Proposition 7.6 & §7 & \texttt{test\_330} P5--P6;
\texttt{test\_338} P7 \\
Proposition 7.4 & §7 & \texttt{test\_338} P1, P3; the chart's rotation,
\texttt{test\_344} P1 \\
Corollary 7.5 & §7 & \texttt{test\_338} P2--P6, P8; \texttt{test\_337}
P7 \\
Theorem G & §7 & \texttt{test\_339}; \texttt{test\_338} P4; the tilted
metric is not round, \texttt{test\_354} P6 \\
Theorem 7.7 & §7 & proof; the combined family, \texttt{test\_354} P5;
\texttt{test\_340} \\
Theorem 7.8 & §7 & \texttt{test\_3012} P1--P6 (exact jets), with the
round control C1 and the controls C2--C3 \\
Theorem 7.9 & §7 & \texttt{test\_3013} P1--P6 (exact, at finite
amplitude), with the controls C1--C2 \\
Proposition 8.1 & §8 & \texttt{test\_341} P1--P2 (\(\mathcal T\));
\texttt{test\_331} (\(\mathcal R\)) \\
§8, the dualisation \(W^{cd}\) & §8 & \texttt{test\_626} P1--P2
(symbolic) \\
Proposition 8.2 and its example & §8 & \texttt{test\_329} P1--P2;
\texttt{test\_331} P3; (2) pointwise, \texttt{test\_344} P3 \\
The symbol near the degenerate locus & §8 & \texttt{test\_341} P3 (rank
exact; singular values in floating point); the characteristic covector,
\texttt{test\_354} P6 \\
Proposition 8.3; Theorem 8.4; Corollary 8.5 & §8 & \texttt{test\_342};
\texttt{test\_329} P3--P4; \texttt{test\_331} P4; scalar \(B\),
\texttt{test\_354} P6 \\
Theorem 9.1; Corollary 9.2; Proposition 9.3 & §9 & \texttt{test\_343} \\
Proposition 9.4 & §9 & \texttt{test\_334} \\
Theorem 8.6 and its controls & §8 & \texttt{test\_640} P1--P4 (exact,
symbolic) \\
The count of §10 & §10 & \texttt{test\_330} P4 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used throughout, under the author's direction, for:

\begin{itemize}
\tightlist
\item
  derivation and derivation-checking;
\item
  drafting;
\item
  writing and running the verification scripts;
\item
  an independent referee read of this draft, by a separate instance that
  had not seen it written, and further independent reads by Google Deep
  Review and by ChatGPT (October 2026). The last supplied the proofs of
  Theorem C(3) at every shape operator and of Theorem 7.7. A review by
  Gemini (November 2026) supplied the identity \(DF_\gamma = DC_\gamma\)
  of Remark 6.1, the intertwiner and the count of ten as a theorem
  there, and the dualisation of \(\mathcal R\) after Proposition 8.1. A
  second Gemini review (November 2026) proposed Theorem 8.6, by an
  argument from Schur's lemma that does not decide it alone (§8.4); the
  proof here is the finite check. Gemini's extensions of this paper
  (November 2026) supplied the family of Theorem 7.8 and the identities
  of Theorem 7.9, which were checked here by hand and by
  \texttt{test\_3012} and \texttt{test\_3013}.
\end{itemize}

Every load-bearing claim is gated by the scripts above. An independent
machine-assisted audit (October 2026) of the earlier mathematics papers
preceded this draft. Results credited to it in the text are its own, and
each is also checked by a script here. All errors remain the author's.

\hypertarget{appendix-c.-changes-from-the-deposited-versions}{%
\subsection{Appendix C. Changes from the deposited
versions}\label{appendix-c.-changes-from-the-deposited-versions}}

This paper supersedes, for local questions, mathematics paper 1
(Thrussell 2026a, deposited as version 3), mathematics paper 2
(Thrussell 2026b, version 2) and mathematics paper 4 (Thrussell 2026d,
draft 1). The statements below change. Labels such as ``Theorem E''
refer to the paper named, and the corresponding result here is given in
brackets. The global results of papers 2, 3 and 5 (Thrussell 2026b, c,
e) are treated in the companion paper.

\textbf{Mathematics paper 1.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Theorem A(2)'s proof assumed every eigenvalue of \(\mathbb M\)
  positive. It needs only nonzero eigenvalues with positive product
  (§3).
\item
  The example of the Riemannian Schwarzschild metric was called
  complete. The exterior sheet is not. The complete hypersurface is the
  two-ended Flamm surface (Example 3.3).
\item
  Global sufficiency needs a simply connected domain, or trivial
  monodromy. The round \(\mathbb{RP}^3\) satisfies \(F = 0\) and is not
  realizable (Remark 3.2).
\item
  Theorem D(2) {[}here Theorem F(2){]} excludes \(\ell \geq 2\) only
  within its own family. This was corrected in the repository's version
  4, which is not deposited.
\item
  Proposition F's ``invariant splitting'' into translations, moduli and
  Lie directions overlaps, and the shell dipole is a local deformation
  on punctured shells, not a global smooth modulus (Proposition 6.2).
\item
  Theorem E {[}here Theorem G{]} is stated on interior shells. Its
  general-base statements are exact checks on three bases, not a theorem
  for every base. The transversal zero they report comes from freezing
  the drift's coefficients at a point; with the drift itself the zero is
  a double root on every base with \(\Phi' \neq 0\) (Theorem 7.7). Its
  route 1 is now identified as the tilt (Corollary 7.5).
\item
  Appendix N's description of \(\mathfrak D\)'s zero set as open is
  withdrawn (Proposition 7.1). \(F\)'s need for three derivatives is
  separated from the flexibility thresholds (§11).
\item
  §10 on higher dimensions: the reduction gives a contracted identity,
  not the Gauss equation (§12).
\end{enumerate}

\textbf{Mathematics paper 2.} The meagreness proof local to the round
sphere is replaced by one on the whole nondegenerate domain, on both
branches (Theorem D). The TT levels are relabelled to the single
convention of §2.6.

\textbf{Mathematics paper 4.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  ``Nine Codazzi components against six'': the count is nine components,
  four identities, five conditions, at every nondegenerate shape
  operator (Theorem C(2)).
\item
  The rank and kernel theorems were established at sample shape
  operators. They are now proved for every nondegenerate \(K\) (Theorem
  B).
\item
  TT-injectivity was claimed wherever \(\det\mathbb M \neq 0\). It holds
  exactly where \(\sigma_1g - K\) is definite (Theorem B(2)).
  Overdetermined ellipticity was claimed on the same set. Modulo
  diffeomorphisms it holds nowhere, because the symbol also kills the
  normal direction \(K\); modulo the linearised immersions it holds
  everywhere on \(\mathcal U\) (Corollary 4.2).
\item
  ``The fourth kernel direction is conformal iff \(K \propto g\)'': at a
  fixed covector, iff \(K\vert_{\xi^\perp}\) is scalar (Theorem B(3)).
\item
  Meagreness was argued from a cokernel. That argument is not a proof,
  and is replaced (Theorem D).
\item
  ``\(P\) {[}here \(\mathbb P\){]} vanishes at \(\det\mathbb M = 0\) and
  the equation is vacuous there'': true only where
  \(\mathrm{rank}\,\mathbb M \leq 1\). ``The same symbol'': the same up
  to the factor \(2(\det\mathbb M)^{3/2}\) (Propositions 8.1--8.2).
\item
  Sbrana and Cartan classify the deformable rank-two hypersurfaces, not
  all of them (Corollary 8.5).
\item
  The Cartan characters \((2,2,1)\) and \(\mathrm{rank}\,\tau_4 = 15\)
  are wrong. The correct values are \(\mathrm{rank}\,\tau_4 = 12\) and
  characters \((36, 15, 4)\), from \(\dim g_{3,k} = 55, 19, 4\).
  Cartan's test then holds with equality at every nondegenerate shape
  operator (Theorem C(3)), and the paper's conclusion, that the system
  is involutive, stands.
\item
  The claimed rise of the inverse-free symbol's rank to 3 at the
  degenerate locus is withdrawn. The degeneration of the injectivity
  constant on TT stands (§8.2).
\end{enumerate}

\textbf{Elsewhere in the author's archive.} The claim that an
\(\ell = 1\) radial coefficient forces a chart drift of matching
amplitude (the ``amplitude half'' of what the archive calls the canal
tie) is false. When \(\alpha \not\equiv 0\), which holds on the positive
branch, an \(\ell = 1\) radial coefficient is realized by a tilt with no
chart drift (Corollary 7.5(2)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Agaoka, Y. and Hashinaga, T. (2022). Intrinsic characterization of
3-dimensional Riemannian submanifolds of \(\mathbb R^4\).
arXiv:2206.03634.

Allendoerfer, C. B. (1939). Rigidity for spaces of class greater than
one. \emph{Amer. J. Math.} \textbf{61}, 633--644.

Ashtekar, A. (1986). New variables for classical and quantum gravity.
\emph{Phys. Rev.~Lett.} \textbf{57}, 2244--2247.

Bär, C., Gauduchon, P. and Moroianu, A. (2005). Generalized cylinders in
semi-Riemannian and spin geometry. \emph{Math. Z.} \textbf{249},
545--580. arXiv:math/0303095.

Beckner, W. (1993). Sharp Sobolev inequalities on the sphere and the
Moser--Trudinger inequality. \emph{Ann. of Math.} \textbf{138},
213--242.

Beez, R. (1876). Zur Theorie des Krümmungsmaasses von Mannigfaltigkeiten
höherer Ordnung. \emph{Z. Math. Phys.} \textbf{21}, 373--401.

Berger, E., Bryant, R. and Griffiths, P. (1983). The Gauss equations and
rigidity of isometric embeddings. \emph{Duke Math. J.} \textbf{50},
803--892.

Besse, A. L. (1987). \emph{Einstein Manifolds}. Springer, Berlin.
{[}Chapter 16 appendix on Codazzi tensors, by A. Derdziński.{]}

Borisov, Yu. F. (1959, 1960). On parallel displacement on a smooth
surface. \emph{Vestnik Leningrad. Univ.} \textbf{14} (13), 20--26;
\textbf{15} (19), 127--129.

Borisov, Yu. F. (1965). \(C^{1,\alpha}\)-isometric immersions of
Riemannian spaces. \emph{Dokl. Akad. Nauk SSSR} \textbf{163}, 11--13.

Borisov, Yu. F. (2004). Irregular surfaces of the class \(C^{1,\beta}\)
with an analytic metric. \emph{Sibirsk. Mat. Zh.} \textbf{45}, 25--61.

Branson, T. (1995). Sharp inequalities, the functional determinant, and
the complementary series. \emph{Trans. Amer. Math. Soc.} \textbf{347},
3671--3742.

Brezis, H. and Nguyen, H.-M. (2011). The Jacobian determinant revisited.
\emph{Invent. Math.} \textbf{185}, 17--54.

Bryan, P., Ivaki, M. N. and Scheuer, J. (2019). Negatively curved
three-manifolds, hyperbolic metrics, isometric embeddings in Minkowski
space and the cross curvature flow. arXiv:1906.02381.

Bryant, R. L., Chern, S.-S., Gardner, R. B., Goldschmidt, H. L. and
Griffiths, P. A. (1991). \emph{Exterior Differential Systems}. MSRI
Publications \textbf{18}, Springer, New York.

Buckley, R. G. and Schlegel, E. M. (2020). Physical geometry of the
quasispherical Szekeres models. arXiv:1908.02697.

Cao, W., Hirsch, J. and Inauen, D. (2025). A Nash--Kuiper theorem for
isometric immersions beyond Borisov's exponent. arXiv:2503.13867.

Cartan, É. (1916). La déformation des hypersurfaces dans l'espace
euclidien réel à \(n\) dimensions. \emph{Bull. Soc. Math. France}
\textbf{44}, 65--99.

Cartan, É. (1917). La déformation des hypersurfaces dans l'espace
conforme réel à \(n \geq 5\) dimensions. \emph{Bull. Soc. Math. France}
\textbf{45}, 57--121.

Cartan, É. (1927). Sur la possibilité de plonger un espace riemannien
donné dans un espace euclidien. \emph{Ann. Soc. Polon. Math.}
\textbf{6}, 1--7.

Chow, B. and Hamilton, R. S. (2004). The cross curvature flow of
3-manifolds with negative sectional curvature. \emph{Turkish J. Math.}
\textbf{28}, 1--10.

Chow, W.-L. (1949). On the geometry of algebraic homogeneous spaces.
\emph{Ann. of Math.} \textbf{50}, 32--67.

Conti, S., De Lellis, C. and Székelyhidi, L., Jr.~(2012).
\(h\)-principle and rigidity for \(C^{1,\alpha}\) isometric embeddings.
In \emph{Nonlinear Partial Differential Equations}, Abel Symposia
\textbf{7}, Springer, 83--116.

Dajczer, M. and Tojeiro, R. (2019). \emph{Submanifold Theory: Beyond an
Introduction}. Springer, New York.

Dajczer, M., Florit, L. and Tojeiro, R. (1998). On deformable
hypersurfaces in space forms. \emph{Ann. Mat. Pura Appl.} \textbf{174},
361--390.

Derdziński, A. and Shen, C.-L. (1983). Codazzi tensor fields, curvature
and Pontryagin forms. \emph{Proc. London Math. Soc.} (3) \textbf{47},
15--26.

Eiesland, J. (1925). The group of motions of an Einstein space.
\emph{Trans. Amer. Math. Soc.} \textbf{27}, 213--245.

Ferus, D. (1981). A remark on Codazzi tensors in constant curvature
spaces. In \emph{Global Differential Geometry and Global Analysis},
Lecture Notes in Math. \textbf{838}, Springer, 257.

Fodor, D. G. (2019). Isometric immersions of Riemannian manifolds in
\(k\)-codimensional Euclidean space. arXiv:1908.11616.

Gilkey, P. B. (1995). \emph{Invariance Theory, the Heat Equation, and
the Atiyah--Singer Index Theorem}, 2nd ed.~CRC Press, Boca Raton.

Goldschmidt, H. (1967). Integrability criteria for systems of nonlinear
partial differential equations. \emph{J. Differential Geom.} \textbf{1},
269--307.

Gromov, M. (1986). \emph{Partial Differential Relations}. Springer,
Berlin.

Hartman, P. and Nirenberg, L. (1959). On spherical image maps whose
Jacobians do not change sign. \emph{Amer. J. Math.} \textbf{81},
901--920.

Hellaby, C. and Buckley, R. G. (2020). Rotation, embedding and topology
for the Szekeres geometry. arXiv:2012.03192.

Hellaby, C. and Krasiński, A. (2002). You can't get through Szekeres
wormholes, or regularity, topology and causality in quasispherical
Szekeres models. \emph{Phys. Rev.~D} \textbf{66}, 084011.

Huisken, G. and Sinestrari, C. (2009). Mean curvature flow with
surgeries of two-convex hypersurfaces. \emph{Invent. Math.}
\textbf{175}, 137--221.

Janet, M. (1926). Sur la possibilité de plonger un espace riemannien
donné dans un espace euclidien. \emph{Ann. Soc. Polon. Math.}
\textbf{5}, 38--43.

Karmarkar, K. R. (1948). Gravitational metrics of spherical symmetry and
class one. \emph{Proc. Indian Acad. Sci.} \textbf{A27}, 56--60.

Killing, W. (1885). \emph{Die nicht-euklidischen Raumformen in
analytischer Behandlung}. Teubner, Leipzig.

Kuiper, N. H. (1955). On \(C^1\)-isometric imbeddings, I, II.
\emph{Nederl. Akad. Wetensch. Proc.} A \textbf{58}, 545--556, 683--689.

Kupferman, R., Maor, C. and Shachar, A. (2019). Reshetnyak rigidity for
Riemannian manifolds. \emph{Arch. Ration. Mech. Anal.} \textbf{231}.
arXiv:1701.08892.

Labbi, M.-L. (2007). On \((2k)\)-minimal submanifolds. arXiv:0706.3092.

Lawn, M.-A. and Roth, J. (2010). Isometric immersions of hypersurfaces
in 4-dimensional manifolds via spinors. \emph{Differential Geom. Appl.}
\textbf{28}, 205--219. arXiv:0803.2621.

Lichnerowicz, A. (1961). Propagateurs et commutateurs en relativité
générale. \emph{Publ. Math. IHÉS} \textbf{10}, 5--56.

Lin, C.-S. (1985). The local isometric embedding in \(\mathbb R^3\) of
2-dimensional Riemannian manifolds with nonnegative curvature. \emph{J.
Differential Geom.} \textbf{21}, 213--230.

Lin, C.-S. (1986). The local isometric embedding in \(\mathbb R^3\) of
two-dimensional Riemannian manifolds with Gaussian curvature changing
sign cleanly. \emph{Comm. Pure Appl. Math.} \textbf{39}, 867--887.

Mardare, S. (2003). On isometric immersions of a Riemannian space with
little regularity. \emph{Anal. Appl.} \textbf{1}, 433--453.

Mardare, S. (2005). On Pfaff systems with \(L^p\) coefficients and their
applications in differential geometry. \emph{J. Math. Pures Appl.}
\textbf{84}, 1659--1692.

Merton, G. (2013). Codazzi tensors with two eigenvalue functions.
\emph{Proc. Amer. Math. Soc.} \textbf{141}, 3265--3273.

Nadirashvili, N. and Yuan, Y. (2002). Counterexamples for local
isometric embedding. arXiv:math/0208127.

Nash, J. (1954). \(C^1\) isometric imbeddings. \emph{Ann. of Math.}
\textbf{60}, 383--396.

Obata, M. (1962). Certain conditions for a Riemannian manifold to be
isometric with a sphere. \emph{J. Math. Soc. Japan} \textbf{14},
333--340.

Pandey, S. N. and Sharma, S. P. (1982). Insufficiency of Karmarkar's
condition. \emph{Gen.~Relativity Gravitation} \textbf{14}, 113--115.

Pogorelov, A. V. (1971). An example of a two-dimensional Riemannian
metric admitting no local realization in \(E_3\). \emph{Dokl. Akad. Nauk
SSSR} \textbf{198}, 42--43.

Reilly, R. C. (1973). Variational properties of functions of the mean
curvatures for hypersurfaces in space forms. \emph{J. Differential
Geom.} \textbf{8}, 465--477.

Rivertz, H. J. (1999). \emph{On Isometric and Conformal Immersions into
Riemannian Manifolds}. Doctoral thesis, University of Oslo.

Rosenson, N. (1940, 1941, 1943). Sur les espaces riemanniens de classe
I; Seconde partie; Troisième partie. \emph{Izv. Akad. Nauk SSSR Ser.
Mat.} \textbf{4}, 181--192; \textbf{5}, 325--351; \textbf{7}, 253--284.

Sbrana, U. (1909). Sulla varietà ad \(n-1\) dimensioni deformabili nello
spazio euclideo ad \(n\) dimensioni. \emph{Rend. Circ. Mat. Palermo}
\textbf{27}, 1--45.

Seiler, W. M. (2010). \emph{Involution: The Formal Theory of
Differential Equations and its Applications in Computer Algebra}.
Springer, Berlin.

Szekeres, P. (1975). A class of inhomogeneous cosmological models.
\emph{Commun. Math. Phys.} \textbf{41}, 55--64.

Thomas, T. Y. (1936). Riemann spaces of class one and their
characterization. \emph{Acta Math.} \textbf{67}, 169--211.

Thrussell, J. (2026a). The Einstein adjugate and the Codazzi
obstruction: realizability of Riemannian three-manifolds as
hypersurfaces of Euclidean four-space (mathematics paper 1), version 3.
Zenodo. doi:10.5281/zenodo.21978286.

Thrussell, J. (2026b). Meagerness of the realizable set for
hypersurfaces of Euclidean four-space (mathematics paper 2). Zenodo.
doi:10.5281/zenodo.22171949.

Thrussell, J. (2026c). An exclusion atlas for the Thurston geometries as
hypersurfaces of Euclidean four-space (mathematics paper 3). Zenodo.
doi:10.5281/zenodo.22172083.

Thrussell, J. (2026d). The realizability operator: symbol, ellipticity,
and meagreness (mathematics paper 4), draft 1. Zenodo.
doi:10.5281/zenodo.22844150.

Thrussell, J. (2026e). The atlas completed: exclusions, the ladder, and
three routes to the round sphere (mathematics paper 5). Zenodo.
doi:10.5281/zenodo.22844201.

Vilms, J. (1977). Local isometric imbedding of Riemannian
\(n\)-manifolds into Euclidean \((n+1)\)-space. \emph{J. Differential
Geom.} \textbf{12}, 197--202.

York, J. W., Jr.~(1973). Conformally invariant orthogonal decomposition
of symmetric tensors on Riemannian manifolds and the initial-value
problem of general relativity. \emph{J. Math. Phys.} \textbf{14},
456--464.

\end{document}